\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem,booktabs,array}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Rational domination and point-supported cycles on fourfolds},pdfauthor={Chunqing Liu and Chuyu Liu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}

\newcommand{\N}{\mathrm N}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\PP}{\mathbf P}
\newcommand{\cO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\cl}{cl}

\newcommand{\perpsum}{\mathbin{\perp}}
\newcommand{\trans}{\mathsf t}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\setlist[itemize]{leftmargin=1.6em}
\title[Rational domination and point-supported cycles]{Rational domination and point-supported cycles on fourfolds}
\author[Chunqing Liu]{Chunqing Liu}
\author[Chuyu Liu]{Chuyu Liu}
\date{4 January 2027}
\thanks{This manuscript is distributed under the Creative Commons Attribution 4.0 International license.}
\begin{document}
\begin{abstract}
Let $X$ be a smooth projective fourfold over an algebraically closed field of positive characteristic. We study the negative index of its numerical primitive intersection form and the codimension-two cycles carried by finitely many fibres of a generically finite morphism. We prove that the primitive negative index is nonincreasing under every dominant rational map of smooth projective fourfolds, including inseparable maps. In particular it is a birational invariant. The proof resolves indeterminacy away from finitely many original source points and compensates the missing divisor directions in a restricted intersection space modulo its radical. For cycles actually supported over finitely many points, we prove that numerical triviality implies vanishing in every invertible-prime realization and in rational crystalline cohomology; their realized span admits one rational Chow idempotent. Finally, we construct contractions for prescribed finite lists of primitive classes, compute the exact minimum over all point-supported corrections after a specified second round of blowups, subject to exceptional-divisor orthogonality, and establish a uniform lower bound that is positive for each fixed nonzero primitive target. A quadric example shows why the first-round cost alone is not stable under further modification. No standard conjecture is assumed. The strict positivity result is restricted to the actual supported primitive space on a fixed strict normal crossing model and its specified ample polarization.
\end{abstract}
\maketitle
\section{Introduction}

The Hodge standard conjecture of Grothendieck \cite{Grothendieck} predicts positivity of the signed primitive intersection pairing. For codimension-two numerical cycles on a fourfold, the intersection pairing is nondegenerate, but its sign on the primitive subspace is a separate problem. A geometric modification can introduce both divisor directions and new middle-dimensional classes. To compare primitive forms, one must account for both contributions on the same geometric object. In this paper the relevant additional classes are represented by surfaces lying over finitely many points.

Throughout, $k$ is an algebraically closed field of characteristic $p>0$, and cycles have rational coefficients unless otherwise specified. For a smooth projective integral fourfold $X$, write
\[
 q_X(x,y)=\deg_X(xy),\qquad
 \rho(X)=\dim_{\Q}\N^1(X),\qquad
 \nu(X)=n_-(q_X)-\rho(X)+1.
\]
We abbreviate $q_X(x,x)$ to $q_X(x)$. Here $n_-$ is computed after extension to $\R$. The divisor index theorem identifies $\nu(X)$ with the negative index of the numerical primitive form for every ample class. In particular, $\nu(X)=0$ is equivalent to strict numerical primitive positivity. This interpretation, and monotonicity for generically finite \emph{morphisms}, are recalled from \cite{LLinertia}. Our first result removes the requirement that the map be a morphism.

\begin{theorem}[Rational domination]\label{thm:intro-domination}
If $W$ and $X$ are smooth projective integral fourfolds over $k$ and $W\dashrightarrow X$ is dominant, then
\begin{equation}\label{eq:intro-domination}
 \nu(X)\leq\nu(W).
\end{equation}
No separability assumption is imposed. Consequently $\nu$ is a birational invariant of smooth projective fourfolds, and numerical primitive positivity descends along dominant rational maps.
\end{theorem}

The theorem is not obtained by assuming a resolution of the graph in dimension four. Embedded resolution of schemes of dimension at most two permits smooth blowups of the source that resolve the map away from finitely many original source points. An alteration of the remaining graph creates a controlled point-fibre subspace. We compare the numerical form on the sum of this subspace and the pullback of the modified source, rather than on the entire altered fourfold. Its radical matters: compensation for divisor directions has to be constructed after passage to the nondegenerate quotient. This is the additional step needed beyond morphism monotonicity. The geometric input is Cossart--Jannsen--Saito's embedded resolution and de Jong's alteration with boundary \cite{CJS,deJong}.

Point fibres also isolate a case in which the distinction between numerical and homological equivalence can be removed without assuming that distinction is absent globally. For a projective generically finite surjection $f:Y\to B$, with $Y$ a smooth projective integral fourfold and $B$ an integral projective fourfold, let $T\subset B$ be finite. An \emph{actually supported cycle} means a class in the image of
\[
 \CH_2\bigl((f^{-1}T)_{\mathrm{red}}\bigr)_{\Q}
       \longrightarrow \CH^2(Y)_{\Q}.
\]
This condition concerns rational equivalence, before taking a numerical quotient.

\begin{theorem}[Faithfulness on actual point fibres]\label{thm:intro-faithfulness}
Let $z\in\CH^2(Y)_{\Q}$ be actually supported over a finite set of points of $B$. If $z$ is numerically trivial, then
\begin{equation}\label{eq:intro-faithfulness}
 \cl_\ell(z)=0\quad(\ell\ne p),\qquad
 \cl_{\mathrm{crys}}(z)=0.
\end{equation}
For every finite list of such cycles, the linear relation kernel in each realization is the scalar extension of the rational numerical relation kernel. Moreover, the realized span of all cycles over a fixed finite set of points is the image of a single idempotent in $\CH^4(Y\times Y)_{\Q}$.
\end{theorem}

The idempotent is the decomposable dual-basis correspondence in \eqref{ps:projector-formula}; faithfulness identifies its image in every realization. It is an actual Chow correspondence, but the asserted identity is on the realized supported span. It is not asserted to be the identity on the supported Chow group. On the same strict normal crossing model, the argument also proves strict positivity on the numerical primitive supported subspace. The support and polarization must remain on that model.

The proof first makes a marked normal crossing calculation. Over a finite field, weights eliminate the discrepancy between restriction to the components and restriction to their union. The remaining perverse summand is generated by explicit algebraic cycles formed from divisors mapping to curves. This makes its annihilation a finite intersection calculation. To pass to an arbitrary algebraically closed field, we spread one fixed finite diagram and the required equalities. We do not assume numerical triviality against every new cycle on every special fibre. In the crystalline argument, ordinary cohomology is obtained with the appropriate duality comparison, and the final passage uses faithful closed-point evaluation of a crystalline isocrystal \cite{AbeCaro,Lazda,BerthelotRigid,MorrowDirect,MorrowVariational}.

The third part asks how much it costs to place a prescribed middle-dimensional class in point fibres. Fix a very ample $H$ on $X$ and write $v=H^4$. Let $S_i\subset X$ be smooth surfaces, $D_i=H^2S_i$, and $a_i=Hc_1(N_{S_i/X})$. Blowing up disjoint curves cut on these surfaces by one sufficiently high multiple $dH$ gives strict transforms $A_i$ that contract to a single point. For $\beta=\sum c_iA_i$, the exact first-round identity is
\begin{equation}\label{eq:intro-first-cost}
 q_Y(\beta)
 =q_X\Bigl(\sum_i c_iS_i\Bigr)
       +\sum_i c_i^2(d^2D_i-da_i).
\end{equation}
The new summand is not invariant under further modification: a subsequent surface blowup really can supply a negative correction. We therefore include \emph{all} supported corrections after blowing up any subset of the designated $A_i$. Their full intersection form leads to the exact Schur-complement minimum in \eqref{cc:exact-minimum-value}, which is attained by actual rational cycles when the polarization and input are rational.

Under explicit high-degree inequalities, stated in the contraction theorem, this minimum satisfies
\begin{equation}\label{eq:intro-second-cost}
 q_W(\alpha)\geq c^{\trans}Jc+
 \frac{1}{6v}
 \left(\sum_{\Delta_i\ne0}|c_i|D_i\right)^2,
 \qquad
 J_{ij}=S_iS_j-\frac{D_iD_j}{v},
\end{equation}
where $\Delta_i=4S_i^2-\int_{S_i}c_1(N_{S_i/X})^2$. The hypotheses include $H[S_i]=(D_i/v)H^3$. Thus $c^{\trans}Jc$ is the square of the primitive projection of the pushdown. The inequality holds for every ample real class on the specified second model and every actually point-supported correction perpendicular to the new exceptional divisor products. The coefficient $1/(6v)$ is a uniform bound; the exact optimum is the matrix formula. The theorem does not claim that this coefficient is optimal.

After multiplication by one common positive integer clearing denominators, every fixed finite list of rational primitive classes admits actual smooth representatives with a common ample-square shift satisfying the hypotheses. We prove this by an integral $K$-theoretic realization, simultaneous determinantal smoothing, and an explicit calculation of the normal-bundle discriminant. This availability is essential: the inequalities apply to a geometric construction attached to arbitrary fixed inputs, not only to a formal intersection matrix. They still concern the stated two rounds of blowups, and do not exclude unrelated correspondences or arbitrary subsequent modifications.

\subsection*{Relation to previous work}
The numerical decomposition and its signature criterion are classical; compare \cite[Proposition 3.15]{Ancona}. The smooth-center blowup calculation uses \cite{Fulton}; both calculations are also recorded in \cite[Propositions 14.2 and 14.6]{VLiu}. The morphism comparison, numerical pushforward vanishing lemma (Section~2.1), and uniruled positivity used here are from \cite{LLinertia}. The marked normal crossing calculation is a relative supported sign calculation for a specified subspace, related to signed forms on degenerate fibres in \cite{BGS}. Refined intersection forms and perverse decompositions for algebraic maps have their conceptual predecessor in the work of de Cataldo--Migliorini \cite{dCMHodge}. In particular, their analysis of isolated fourfold singularities separates the exceptional-divisor block from a polarized complementary block \cite[Section~2.4]{dCMIntersection}. Their complex Hodge-theoretic sign input is not imported into characteristic $p$. The Chow-motivic decomposition for semismall maps in \cite{dCMSemismall} already constructs algebraic projectors, and the authors describe the extension to $\ell$-adic coefficients over an algebraically closed field. Here the map need not be semismall: a point fibre may have dimension three. We identify only the realized span of actual supported algebraic cycles, including in crystalline cohomology, rather than asserting a Chow-motivic decomposition of the entire proper map.

Previous constructions on fourfolds give complementary results. The self-dual Chow idempotent of \cite[Theorem 1.2]{LLPrime} splits the primitive numerical form of a specified equivariant complete intersection; it is not a projector onto the realized span of arbitrary point-supported cycles. The positive horizontal and vertical summands of \cite[Theorem 1.1]{LLSurface} belong to a prescribed pairing on a surface fibration, with an actual Chow remainder of unspecified sign. The rank-four symplectic constructions and common-surface pairing identities in \cite[Theorems 2.6 and 5.1]{LLSymplectic} concern a different realization of codimension-two classes. The determinantal construction in Section~\ref{sec:contraction-realization} instead uses an unrestricted common rank, simultaneous representatives on the original fourfold, and their explicit normal discriminant. The realization of classes by Chern classes and smoothing constructions on Grassmannians has the classical precedent \cite[Section~5, Lemma 5.4 and Theorems 5.2 and 5.8]{Kleiman1969}. The complete numerical models of \cite{LLTrace} apply to specified families, rather than to the actual point-fibre subgroup of an arbitrary generically finite morphism considered here.

Chen's recent preprint \cite[Corollary 9.1]{Chen} states numerical primitive positivity and coincidence of numerical and $\ell$-adic homological equivalence in codimension two over arbitrary algebraically closed fields of positive characteristic. That is a broader qualitative statement than the corresponding sign and $\ell$-adic consequences here. We record its stated scope without taking its comparison argument as an input. The present proofs are independent of that preprint and of the recent divisor Tate results. Our conclusions include explicit support, rational-map and cost constructions; they do not establish universal positivity or a universal numerical--homological comparison. No new example with $\nu(X)>0$ is constructed.

The three arguments have separate dependencies. Rational domination uses the marked numerical calculation and the numerical pushforward vanishing lemma, but not crystalline theory. Faithfulness uses the marked calculation, finite-field decomposition and specialization, but not rational domination. The contraction estimates use the divisor index theorem and blowup formulas, and do not assume either of the preceding global conclusions.

\section{Numerical forms and actual support}\label{sec:preliminaries}

For a smooth projective variety $X$, $\N^r(X)$ denotes $\CH^r(X)_{\Q}$ modulo numerical equivalence. The pairing between complementary numerical groups is perfect. We write $\N^r(X)_{\R}$ for its real extension. The negative index of a possibly degenerate symmetric form means the dimension of a maximal negative definite subspace; passage to the quotient by the radical does not change that index.

On a smooth projective fourfold, the divisor index theorem gives, for an ample rational $h$,
\begin{equation}\label{eq:primitive-decomposition}
 \N^2(X)_{\R}=h\N^1(X)_{\R}\perpsum P_h(X)_{\R},
 \qquad
 P_h(X)=\ker\bigl(h:\N^2(X)\to\N^3(X)\bigr).
\end{equation}
Indeed the form on $h\N^1(X)$ is the divisor form $\int_Xh^2DD'$ of signature $(1,\rho(X)-1)$; its nondegeneracy gives injectivity of multiplication by $h$, and its orthogonal complement is the displayed kernel. Hence
\begin{equation}\label{eq:inertia-definition}
 \nu(X)=n_-(q_X|_{P_h(X)})=n_-(q_X)-\rho(X)+1.
\end{equation}
These facts use numerical equivalence and divisor index only. In particular, they make no assertion that an arbitrary numerically trivial codimension-two cycle has zero cohomology class.

We will also use a mixed version. If $A,B$ are nef divisors, the form
\[
 (D,E)\longmapsto \int_X ABDE
\]
has positive index at most one. Approximate $A$ and $B$ by ample rational classes, cut a smooth complete-intersection surface, apply surface index, and pass to the limit of the resulting real symmetric matrices. If the limiting form has a positive-square vector, its perpendicular is negative semidefinite. For a nef nonzero class on a smooth projective surface, the same perpendicular conclusion holds even if that class has square zero. We use the usual intersection operations, support properties and blowup formulas of \cite{Fulton}.

\begin{definition}\label{def:actual-support}
Let $f:Y\to B$ be projective and generically finite, with $Y$ a smooth projective integral fourfold. For a finite reduced closed subset $T\subset B$, let
\[
 V_T(Y)=\im\left(\CH_2((f^{-1}T)_{\mathrm{red}})_{\Q}
                 \longrightarrow\N^2(Y)\right),
\]
and let $E_T(Y)\subset\N^1(Y)$ be the span of the prime divisors contained in $f^{-1}T$. A Chow class is \emph{actually supported over $T$} if it is in the image of the same map before passing to $\N^2(Y)$.
\end{definition}

The definition permits rational combinations, including negative coefficients. Saying that a numerical class lies in $V_T(Y)$ is weaker than asserting actual support for a prescribed Chow representative. The faithfulness theorem uses the latter assertion.

For a generically finite proper map $g:Y'\to Y$ between smooth varieties, pullback and pushforward satisfy
\begin{equation}\label{eq:full-degree}
 g_*g^*=(\deg g)\id.
\end{equation}
The degree is the full degree of function fields. The same formula holds in the realizations considered here; no inseparable factor is discarded. Pullback of an actually supported class has an actually supported representative over the inverse image, by the refined intersection and localization properties.

We use $H_v$ for either $\ell$-adic cohomology, $\ell\ne p$, with coefficient field $K_v=\Q_\ell$, or rational crystalline cohomology with $K_v=\operatorname{Frac}W(k)$. Tate twists are displayed when needed to distinguish the cycle or duality normalization and otherwise suppressed in intersection calculations. Over a finite field, weights and decomposition are used geometrically after extension of the coefficient field. Geometric semisimplicity is not an assertion that Frobenius acts semisimply.

\section{The marked normal crossing calculation}\label{sec:marked-snc}

We give the numerical calculation on the precise model needed below. Let $g:Y\to B$ be projective and generically finite, where $Y$ is a smooth projective integral fourfold and $B$ is projective integral. Let $T\subset B$ be finite. Suppose an ample effective Cartier divisor $H_0$ through $T$ has pullback
\begin{equation}\label{eq:snc-boundary}
 N=g^*H_0=\sum_i m_iY_i,\qquad m_i>0,
\end{equation}
whose reduced support is a strict normal crossing divisor, and suppose
\[
 F=(g^{-1}T)_{\mathrm{red}}=\bigcup_{i\in I}Y_i.
\]
Set $V=V_T(Y)$ and $E=E_T(Y)$. This calculation is the marked version of the relative supported sign argument in \cite{LLinertia}.

\begin{lemma}[Marked supported sign]\label{lem:marked-snc}
For every ample rational divisor $A$ on $Y$,
\begin{equation}\label{eq:marked-sign}
 q_Y\geq0\ \text{on } V\cap(AE)^\perp,
 \qquad n_-(q_Y|_V)=\dim E.
\end{equation}
The prime divisors contained in $F$ are numerically independent.
\end{lemma}

\begin{proof}
We first prove nonnegativity for rational classes using actual representatives. Every surface contained in $F$ is a divisor on some smooth $Y_i$. Write
\[
 z=\sum_i m_i(i_i)_*a_i,
\]
where $i_i:Y_i\hookrightarrow Y$ and $a_i$ is a rational divisor, initially zero for $i\notin I$. Index each connected component $S_e$ of $Y_i\cap Y_j$ by an oriented edge $e=ij$, and put
\[
 (\delta a)_e=a_j|_{S_e}-a_i|_{S_e}.
\]
An edge is selected if its image lies in $T$. Every edge incident to a marked vertex $i\in I$ is selected.

For an antisymmetric rational array $c$ on selected edges, extended by zero on other edges, define divisors on the components by
\begin{equation}\label{eq:edge-correction}
 d_i(c)=\sum_{e=ij}m_jc_{ij}S_e.
\end{equation}
Replacing $a_i$ by $a_i+d_i(c)$ leaves $z$ unchanged in the Chow group: the two pushforwards from each double surface cancel with weights $m_im_j$. Each corrected divisor still satisfies $(N|_{Y_i})a_i=0$. On marked components $N$ is trivial; on unmarked components every correction is supported over $T$. The self-intersection identity
\[
 m_iY_i|_{Y_i}=N|_{Y_i}-\sum_{e=ij}m_jS_e
\]
therefore gives, for any two such representatives,
\begin{equation}\label{eq:snc-square}
 q_Y(z,z')=-\sum_{e=ij}m_im_j\int_{S_e}(\delta a)_e(\delta a')_e.
\end{equation}
This sum includes the unselected edges.

Give the selected edge space the positive inner product with weights $m_im_j\int_{S_e}A^2$. Give the space indexed by connected triple curves the weights $m_im_jm_k\int A$. Let $d_0$ take the oriented differences of vertex arrays supported on $I$, and let $d_1$ take the cyclic sum around each triple, with zero coefficient on unselected edges. Then $d_1d_0=0$. Define
\[
 u(a)_e=\frac{\int_{S_e}A(\delta a)_e}{\int_{S_e}A^2}
 \quad\text{on selected edges}.
\]
Expanding intersections on each component yields
\begin{align}
 \sum_i m_i\int_{Y_i}Aa_i d_i(c)
     &=-\langle u(a),c\rangle,\label{eq:edge-first}\\
 \sum_i m_i\int_{Y_i}A d_i(c)^2
     &=-\|d_1c\|^2.\label{eq:edge-second}
\end{align}
For the second identity, the diagonal terms use $N|_{S_e}=0$ on every selected edge. On a triple curve, the cross terms complete the square of the cyclic sum. Triples with only some selected edges are included with the remaining coefficients zero. Polarization gives
\begin{equation}\label{eq:edge-laplacian}
 u(d(c))=d_1^*d_1c.
\end{equation}

Assume $z\perp AE$. Applying \eqref{eq:snc-square} to marked vertex multiples of $A$ gives $u(a)\perp\im d_0$. Take $c\in\ker d_1$ and subtract its orthogonal projection to $\im d_0$. This does not change $\langle u(a),c\rangle$ and leaves $c\in\ker d_1$. The adjusted $c$ satisfies
\[
 \int_{Y_i}A^2d_i(c)=0\quad(i\in I).
\]
On a smooth sufficiently high $A$-section of each marked threefold, the divisor index theorem gives $\int A d_i(c)^2\leq0$. An unmarked component with nonzero $d_i(c)$ meets $F$ and has positive-dimensional image. The nef class $N$ on its $A$-section is nonzero and perpendicular to $d_i(c)$, so surface index gives the same inequality, also when this nef class has square zero. Their weighted sum is zero by \eqref{eq:edge-second}. On every marked component, the restriction of $d_i(c)$ to the $A$-section is thus numerically zero. The original $a_i$ vanish on the unmarked components, and \eqref{eq:edge-first} now implies $u(a)\perp\ker d_1$.

It follows that the rational equation $d_1^*d_1c=-u(a)$ has a solution. After this correction, all selected differences are $A$-primitive. An unselected difference is supported over $T$. If nonzero, its double surface has positive-dimensional image and the difference is perpendicular to the nonzero nef class $N$ on that surface. Thus every square in \eqref{eq:snc-square} is nonpositive by surface index. This proves $q_Y(z,z)\geq0$. The condition defining the orthogonal subspace is rational, so density gives the assertion over $\R$.

For the index and independence statements, choose any ample $H$ on $B$ and set $L_0=g^*H$. In the divisor form $\int_YA^2DD'$, $L_0$ has positive square and every divisor over $T$ is perpendicular to $L_0$. Hence the form is negative definite on their numerical span. A numerical relation among the formal prime divisors can be separated into effective parts $D_+\equiv D_-$ having no common prime component. A nonzero $D_+$ has positive ample degree, hence is numerically nonzero, so
\[
 0>\int_YA^2D_+^2=\int_YA^2D_+D_-\geq0,
\]
a contradiction. A relation with only one effective part is excluded by ample degree as well. The classes $AE$ consequently form a negative definite subspace of $V$ of dimension $\dim E$. Its perpendicular in $V$ is nonnegative by the first part, proving \eqref{eq:marked-sign}.
\end{proof}

\begin{remark}\label{rem:snc-lower-only}
The lower bound $n_-(q_Y|_{V_T(Y)})\geq\dim E_T(Y)$, and the independence of the prime divisors over $T$, use only the last paragraph. They remain valid without the normal crossing hypothesis. The reverse inequality is the part that uses the marked calculation.
\end{remark}

\section{Rational domination of fourfolds}
\label{sec:rational-domination}

Throughout this section, \(k\) is algebraically closed of characteristic
\(p>0\). For a smooth projective integral fourfold \(T\), write
\[
 q_T(x,y)=\deg_T(xy),\qquad \rho(T)=\dim_{\Q}\N^1(T),\qquad
 \nu(T)=n_-(q_T)-\rho(T)+1.
\]
The negative index is calculated over \(\R\). For an ample rational
divisor \(h\), the divisor index theorem gives
\begin{equation}
 \N^2(T)_{\R}=h\N^1(T)_{\R}\perp P_h(T),\qquad
 P_h(T)=\ker\bigl(h:\N^2(T)_{\R}\longrightarrow\N^3(T)_{\R}\bigr),
 \label{eq:rd-primitive-decomposition}
\end{equation}
where the first summand has signature \((1,\rho(T)-1)\).
Thus \(\nu(T)=n_-(q_T|_{P_h(T)})\) is nonnegative and independent of
\(h\). Both the numerical middle pairing and its primitive summand are
nondegenerate.

\begin{theorem}[Rational domination]
\label{thm:rational-domination}
Let \(W,X\) be smooth projective integral fourfolds over \(k\). Every
dominant rational map \(\phi:W\dashrightarrow X\) satisfies
\begin{equation}
 \nu(X)\leq\nu(W).
 \label{eq:rd-main}
\end{equation}
The map need not be separable.
\end{theorem}

We resolve the map away from finitely many points of the original
source. A selected alteration then places the remaining error in the
point-supported space of Lemma~\ref{lem:marked-snc}. The comparison
takes place in a restricted middle-cycle space whose pairing may be
degenerate; the compensation construction below accounts for its
entire radical.

\subsection{Resolution away from a finite set}

\begin{lemma}
\label{lem:rd-local-resolution}
There are a succession \(w:W'\to W\) of blowups with smooth centers of
dimension at most two and a finite subset \(Z\subset W\) such that
\(\phi w\) is a morphism on \(W'\setminus w^{-1}Z\).
\end{lemma}

\begin{proof}
At any stage the image in \(W\) of the current indeterminacy locus is
closed, because the current map to \(W\) is proper. It is contained in
the original indeterminacy locus, which has codimension at least two.
Suppose that this image has a positive-dimensional irreducible
component \(C\), with generic point \(c\). Localize the current model:
\[
 T=W'\times_W\operatorname{Spec}\cO_{W,c}.
\]
The local rings retained by this localization are local rings of
\(W'\). Thus \(T\) is regular, excellent and Noetherian. Every
retained point has residue-field transcendence degree at least
\(\dim C\) over \(k\), so its local dimension is at most
\(4-\dim C\leq3\). Consequently \(\dim T\leq3\). This uses
regular local rings, not smoothness over the generally imperfect
field \(k(C)\).

Embed \(X\) in projective space. Omit identically zero coordinates,
and represent the map by nonzero elements of \(k(W)\). Multiplication
by a common nonzero element of \(\cO_{W,c}\) makes these coordinates
regular on \(T\). Their product defines a divisor whose reduced
support has dimension at most two. The embedded resolution theorem
of Cossart--Jannsen--Saito, including its boundary form
\cite[Theorem~0.2, Corollary~0.4 and Theorem~5.9(a)]{CJS}, makes
its total reduced inverse image a strict normal crossing divisor
by regular-center blowups.

Each coordinate ratio is now a unit times a Laurent monomial in the
boundary parameters. For one ratio, suppose intersecting prime
branches have opposite orders \(a,-b\), with \(a,b>0\). Choose such
a pair maximizing \(ab\), and blow up their entire regular
intersection. The old branches become disjoint, and the new branch
has order \(a-b\). No third SNC branch contains an irreducible
component of the center. Every new opposite-sign product is
strictly smaller than an old intersecting opposite-sign product.
The maximum product, followed by the number of pairs attaining it,
therefore decreases lexicographically. This procedure terminates.

Process all coordinate ratios in turn. The property that a ratio
or its inverse is regular at each point persists under further
pullback. At the end the coordinates are totally ordered by
divisibility in each local ring. One divides all the others,
extending the map to projective space. Its image lies in \(X\)
by density.

We globalize the local blowups while retaining a smooth ambient
fourfold. Omit Cartier centers. The reduced closure of any remaining
regular center has codimension at least two, hence dimension at
most two. Its singular locus is disjoint from the entire
localization. Apply no-boundary embedded resolution
\cite[Theorem~0.2]{CJS} to this closure, then blow up its smooth
strict transform. The preliminary blowups are the identity after
localization. If closure components meet elsewhere, use their
reduced union. Regular centers over the perfect field \(k\) are
smooth. This realizes each local step globally. This auxiliary
no-boundary resolution is distinct from the earlier boundary
resolution: tangency to a boundary can require a center even
where the strict transform is smooth.

The new map is defined above \(c\). Precomposition cannot create
indeterminacy above a point of \(W\) where the preceding map was
defined on the whole inverse image. The closed bad image therefore
strictly decreases. Noetherian termination leaves a zero-dimensional
closed subset, the required finite set \(Z\).
\end{proof}

\begin{lemma}
\label{lem:rd-blowup}
A blowup with smooth center in a smooth projective fourfold preserves
\(\nu\).
\end{lemma}

\begin{proof}
A Cartier-center blowup is an isomorphism. For a connected center
of codimension at least two, the Chow blowup formula, its transpose
and the projection formula give an orthogonal decomposition of
numerical middle cycles \cite{Fulton}. If \(j\) is the exceptional
inclusion and \(\xi\) the tautological class, \(j^*j_*=-\xi\)
computes the additional block.

For a surface center the block is the negative of its divisor
intersection form, with negative index one. For a curve center the
point and tautological coordinates have matrix
\[
 \begin{pmatrix}0&-1\\-1&*\end{pmatrix},
\]
also with negative index one. For a point center the single
additional middle coordinate has square \(-1\). The old block is
orthogonal to the additional block, and the divisor rank increases
by one. Hence \(n_-(q)-\rho+1\) is unchanged. The splitting maps
and their transposes show that these decompositions descend to
numerical equivalence. Treat a disconnected smooth center
componentwise.
\end{proof}

\subsection{The selected graph alteration}

Choose \(w\) and \(Z\) as in Lemma~\ref{lem:rd-local-resolution}.
If \(Z\ne\varnothing\), take the closed graph of \(\phi w\) and
blow up the reduced inverse-image ideal of \(Z\) on the graph.
Choose an ample effective Cartier divisor \(H_0\) on \(W\)
containing \(Z\). Apply the alteration theorem with boundary to its
entire inverse image \cite[Theorem~4.1]{deJong}. We obtain a smooth
projective integral fourfold \(Y\) and generically finite morphisms
\begin{equation}
 p:Y\longrightarrow W',\qquad f:Y\longrightarrow X,\qquad
 g=wp:Y\longrightarrow W
 \label{eq:rd-diagram}
\end{equation}
such that \(g^*H_0\) has SNC reduced support and
\(F=(g^{-1}Z)_{\mathrm{red}}\) is a union of its components.
If \(Z\) is empty, take \(Y=W'\), \(p=\id\), \(f=\phi w\),
and \(F=\varnothing\). Set \(m=\deg p\), always using the full
positive field degree.

Let \(V\subset\N^2(Y)\) be the numerical image of actual
codimension-two cycles supported in \(F\), and \(E\subset\N^1(Y)\)
the span of its prime divisors. Define \(V'\subset\N^2(W')\)
and \(E'\subset\N^1(W')\) similarly for \(w^{-1}Z\). Put
\begin{equation}
 U=p^*\N^2(W')+V,\qquad
 S=p^*\N^1(W')+E,\qquad s=\dim_{\Q}S.
 \label{eq:rd-US}
\end{equation}

\begin{proposition}
\label{prop:rd-inertia-upper}
The restricted middle pairing on \(U\) satisfies
\begin{equation}
 n_-(q_Y|_U)\leq s-1+\nu(W).
 \label{eq:rd-upper}
\end{equation}
Moreover \(S\cdot S\subset U\). For an ample rational divisor \(h\)
on \(X\), with \(L=f^*h\), one has
\begin{equation}
 L\in S,\qquad f^*P_h(X)\subset U.
 \label{eq:rd-inclusions}
\end{equation}
\end{proposition}

\begin{proof}
The projector \(e=p^*p_*/m\) on middle cycles is self-adjoint and
preserves \(V\). Pushforward and refined pullback preserve the
specified supports, and \(p_*p^*=m\id\). Hence \(e(V)=p^*V'\),
and there are orthogonal direct sums
\begin{equation}
 \begin{split}
 V&=p^*V'\perp(V\cap\ker p_*),\\
 U&=p^*\N^2(W')\perp(V\cap\ker p_*).
 \end{split}
 \label{eq:rd-orthogonal-support}
\end{equation}
The first is a direct sum even when \(V'\) is degenerate: it is
the decomposition of a self-adjoint projector. The full old
middle-cycle space in the second is nondegenerate.

The analogous divisor projection gives
\[
 p^*\N^1(W')\cap E=p^*E',\qquad
 s=\rho(W')+\dim E-\dim E'.
\]
Lemma~\ref{lem:marked-snc} gives \(n_-(q_Y|_V)=\dim E\).
For \(V'\) only the lower bound \(n_-(q_{W'}|_{V'})\geq\dim E'\)
is needed. Choose ample divisors \(A'\) on \(W'\) and \(H\) on
\(W\). In the divisor form \(\int_{W'}A'^2DD'\), the nef and
big vector \(w^*H\) has positive square and is perpendicular to
\(E'\). That form is negative definite on \(E'\), so
\(A'E'\subset V'\) is negative definite of dimension \(\dim E'\).
No SNC assumption on \(W'\) is used here.

Additivity of inertia in \eqref{eq:rd-orthogonal-support} gives
\[
 \begin{split}
 n_-(q_Y|_U)
 &=n_-(q_{W'})+n_-(q_Y|_V)-n_-(q_{W'}|_{V'})\\
 &\leq \rho(W')-1+\nu(W')+\dim E-\dim E'\\
 &=s-1+\nu(W),
 \end{split}
\]
where the last equality uses Lemma~\ref{lem:rd-blowup}.

A product of two pullbacks belongs to \(p^*\N^2(W')\), and
a product containing a supported divisor is supported in \(F\).
Thus \(S\cdot S\subset U\).
For \(r=1,2\), pull back an actual Chow representative from \(X\)
on the smooth open \(W'\setminus w^{-1}Z\), where \(\phi w\)
is a morphism. Extend it to \(W'\) by Chow localization.
Its pullback to \(Y\) agrees with the original \(f^*\)-class
outside \(F\). A second application of Chow localization gives
\[
 f^*\N^r(X)\subset p^*\N^r(W')
   +\{\text{numerical classes supported in }F\}.
\]
This uses actual Chow representatives on proper varieties, not
numerical equivalence on an open variety. It proves
\eqref{eq:rd-inclusions}.
\end{proof}

\subsection{A compensation space for the restricted radical}

We use the following consequence of the divisor index theorem.
For nef divisors \(T_1,T_2\) on a smooth projective fourfold, the form
\[
 (D,D')\longmapsto\int T_1T_2DD'
\]
has positive index at most one. Approximate by ample rational
classes, cut smooth complete-intersection surfaces, and pass to
the limit of the intersection matrices. If the form has a
positive-square vector \(B_0\), it is negative semidefinite on
\(B_0^\perp\). A zero-square vector in that perpendicular lies
in the radical of the entire form: polarize the negative
semidefinite restriction and then use
\(\R B_0+B_0^\perp\).

All spaces below are defined over \(\Q\); signatures are computed
after extension to \(\R\). Put
\[
 \bar U=U/\operatorname{rad}(q_Y|_U),\qquad
 K=\ker\bigl(L:S\longrightarrow\bar U\bigr).
\]
Thus \(D\in K\) initially means only that \(LD\) is in the
radical of the restricted pairing on \(U\).

\begin{proposition}[Negative compensation]
\label{prop:rd-compensation}
There is a rational subspace \(C\subset U\) such that
\[
 \dim C=\dim K,\qquad q_Y|_C<0,\qquad
 C\perp LS,\qquad C\perp f^*\N^2(X).
\]
In particular \(C\) injects into \(\bar U\).
\end{proposition}

\begin{proof}
Fix \(B=p^*H'\), with \(H'\) ample on \(W'\), and an ample
rational divisor \(A\) on \(Y\). The divisors \(L,B,A\) are
nef and big; their fourfold mixed intersections are positive.
Indeed, subtract sufficiently small ample rational classes
from the big nef classes to obtain pseudoeffective classes,
then intersect successively with the remaining nef factors.
This bounds each mixed intersection below by a positive
multiple of an ample fourth power.

\paragraph{Divisor vanishings from the restricted radical.}
For \(D\in K\), the classes \(DB,B^2\) lie in \(U\). Hence
\[
 \int_YD^2LB=\int_YDLB^2=0.
\]
Apply the mixed divisor index observation to
\((T,T')\mapsto\int_YLBTT'\), using the positive-square vector
\(B\). It places \(D\) in the full radical of this divisor form:
\[
 \int_YDLBT=0\qquad(T\in\N^1(Y)).
\]
Vary \(H'\) through the ample cone of \(W'\), which spans
\(\N^1(W')\), to obtain
\[
 \int_YDLp^*D'T=0
 \qquad(D'\in\N^1(W'),\ T\in\N^1(Y)).
\]
For a supported prime divisor \(E_i\), the class \(E_iT\)
belongs to \(V\subset U\); thus \(LD\perp U\) also gives
\(\int_YDLE_iT=0\). We conclude
\begin{equation}
 \int_YDLS_0T=0
 \qquad(S_0\in S,\ T\in\N^1(Y)).
 \label{eq:rd-mixed-vanishing}
\end{equation}
This extension to all \(T\) was obtained from the divisor
forms. It does not assume \(AS\subset U\).

Taking \(S_0=D,B\) and \(T=A\) gives
\[
 D^2LA=DLAB=0.
\]
For the mixed form \((T,T')\mapsto\int_YLATT'\), the vector
\(B\) again has positive square. The same argument puts
\(D\) in its full radical, so
\begin{equation}
 DLA^2=0.
 \label{eq:rd-second-vanishing}
\end{equation}
This second use of the divisor index theorem is needed because
\(A\) need not belong to \(S\).

\paragraph{The known numerical pushforward criterion.}
We use the numerical pushforward vanishing lemma of
\cite[Section~2.1]{LLinertia}. For a generically finite
morphism of smooth projective fourfolds \(f:Y\to X\),
with \(L=f^*h\) and \(A,h\) ample, its hypotheses are
\begin{equation}
 AL^3>0,\qquad AL^2D=ALD^2=0
 \quad\Longrightarrow\quad
 f_*(AD)=0\quad\text{in }\N^2(X).
 \label{eq:rd-pushforward-criterion}
\end{equation}
Here the conclusion tests all middle cycles. To recall the
mechanism, for each Chow lift \(v\) of a numerical middle
basis element on \(X\), one chooses two globally generated
bundles with the same first Chern class and second Chern
classes \(\alpha h^2+\beta v\) and \(\alpha h^2-\beta v\),
where \(\beta>0\). Mixed divisor forms on associated
projective bundles show that \(f_*(AD)\) pairs to zero with
both second Chern classes. Subtraction tests \(v\) itself.
Thus the known lemma proves vanishing against arbitrary
middle classes and does not assume either middle positivity
or \(LD=0\) in the full middle numerical space.

In the present setting \(AL^3>0\). Taking \(S_0=L,D\)
and \(T=A\) in \eqref{eq:rd-mixed-vanishing} gives the
other two hypotheses. Consequently
\begin{equation}
 f_*(AD)=0\qquad(D\in K).
 \label{eq:rd-pushforward-zero}
\end{equation}
The argument works for every ample \(A\).
Ample divisors span \(\N^1(Y)\), so it also gives
\(f_*(BD)=0\).

\paragraph{The supported part of the kernel.}
Define three rational forms on \(K\):
\[
 Q_{00}(D,D')=\int_YB^2DD',\qquad
 Q_{01}(D,D')=\int_YBADD',\qquad
 Q_{11}(D,D')=\int_YA^2DD'.
\]
Equation \eqref{eq:rd-mixed-vanishing} makes \(K\)
perpendicular to the positive-square vector \(L\) in the
first two forms. Equation \eqref{eq:rd-second-vanishing}
provides that perpendicularity for the third.
Thus \(Q_{00},Q_{01}\) are negative semidefinite;
the ordinary ample divisor index theorem makes \(Q_{11}\)
negative definite.

Choose a rational decomposition
\[
 K=K_0\oplus K_1,\qquad
 K_1=\operatorname{rad}(Q_{00}|_K).
\]
If \(D\in K_1\), its square is zero in the full \(B^2\)
divisor form, and it is perpendicular to the positive-square
vector \(L\). It lies in the full radical of that form.
Testing against \(p^*T'\), for all \(T'\in\N^1(W')\), gives
\[
 \int_{W'}H'^2(p_*D)T'=0.
\]
Nondegeneracy of the \(H'^2\) divisor form implies \(p_*D=0\).
Write \(D=p^*d+e_0\), with \(e_0\in E\).
Then \(md+p_*e_0=0\), so \(d\in E'\) and \(p^*d\in E\).
We have proved
\begin{equation}
 K_1\subset E.
 \label{eq:rd-K1-supported}
\end{equation}

\paragraph{The negative perturbation.}
For a positive rational \(t\), define
\[
 C_t(D_0+D_1)=BD_0+(B+tA)D_1
 \qquad(D_0\in K_0,\ D_1\in K_1).
\]
The terms involving \(B\) belong to \(U\); the remaining
term \(AD_1\) is supported in \(F\) by
\eqref{eq:rd-K1-supported}. Thus \(C_t(K)\subset U\).
Equation \eqref{eq:rd-mixed-vanishing} gives
\(C_t(K)\perp LS\). Equation \eqref{eq:rd-pushforward-zero},
its \(B\)-version, and the projection formula give
\(C_t(K)\perp f^*\N^2(X)\).

Since \(K_1\) is the radical of \(Q_{00}|_K\),
the square of \(C_t(D_0+D_1)\) is
\[
 Q_{00}(D_0,D_0)
 +2t\bigl(Q_{01}(D_0,D_1)+Q_{01}(D_1,D_1)\bigr)
 +t^2Q_{11}(D_1,D_1).
\]
Apply \(Q_{01}(D_0+2D_1,D_0+2D_1)\leq0\)
to bound this above by
\begin{equation}
 Q_{00}(D_0,D_0)-\frac t2Q_{01}(D_0,D_0)
 +t^2Q_{11}(D_1,D_1).
 \label{eq:rd-compensation-bound}
\end{equation}
For one uniformly sufficiently small positive rational \(t\),
the first two terms are negative definite on \(K_0\).
The final term is negative definite on \(K_1\).
It follows that \(C_t\) is injective and its image is
negative definite of dimension \(\dim K\).
Fix such a \(t\), and set \(C=C_t(K)\).
A negative definite subspace meets
\(\operatorname{rad}(q_Y|_U)\) only in zero.
\end{proof}

\subsection{The dimension comparison}

\begin{proof}[Proof of Theorem~\ref{thm:rational-domination}]
Work in the perfect real symmetric space \(\bar U_{\R}\).
The image \(\overline{LS}\) has dimension \(s-\dim K\)
and positive index exactly one: its pullback form is
\[
 (D,D')\longmapsto\int_YL^2DD',
\]
which has positive index at most one, and its image contains
\(L^2\) with square \(L^4>0\).
By Proposition~\ref{prop:rd-compensation},
\[
 \overline{LS}\perp\bar C\subset\bar U_{\R}
\]
is a direct sum of dimension \(s\) and positive index one.
It contains a nonpositive subspace of dimension \(s-1\);
possible degeneracy of \(\overline{LS}\) causes no loss in
this count.

Both summands are perpendicular to \(f^*P_h(X)\).
For \(LS\), the projection formula gives
\[
 \int_Y(f^*x)LD=\int_X xh\,f_*D=0
 \qquad(x\in P_h(X),\ D\in S).
\]
For \(C\), use the stronger orthogonality of
Proposition~\ref{prop:rd-compensation}.

A negative definite subspace of \(P_h(X)\) of dimension
\(\nu(X)\) pulls back to a negative definite subspace,
since \(f^*\) multiplies its pairing by the full positive
degree \(\deg f\). It remains injective in \(\bar U_{\R}\).
Its intersection with the preceding nonpositive subspace is
zero: an intersection vector is perpendicular to itself and
also belongs to a negative definite space.
Their orthogonal sum is nonpositive of dimension
\(s-1+\nu(X)\).

The dimension of a nonpositive subspace in a perfect real
symmetric space is at most its negative index. Therefore
Proposition~\ref{prop:rd-inertia-upper} gives
\[
 s-1+\nu(X)\leq n_-(\bar U_{\R})
 =n_-(q_Y|_U)\leq s-1+\nu(W),
\]
as required.
\end{proof}

\subsection{Birational and inseparable consequences}

\begin{corollary}
\label{cor:rd-birational}
The integer \(\nu\) is a birational invariant of smooth
projective fourfolds in positive characteristic.
Strict numerical positivity on the primitive middle space
descends along every dominant rational map between such
fourfolds.
\end{corollary}

\begin{proof}
For a birational map, apply
Theorem~\ref{thm:rational-domination} in both directions.
For the second assertion use \(\nu\geq0\) and the
nondegeneracy in \eqref{eq:rd-primitive-decomposition}.
\end{proof}

\begin{corollary}
\label{cor:rd-inseparable}
If \(\phi:W\dashrightarrow X\) is dominant and purely
inseparable, then \(\nu(W)=\nu(X)\).
\end{corollary}

\begin{proof}
For sufficiently large \(r\), the \(r\)-fold relative
Frobenius of \(W\) factors rationally through \(X\).
Equivalently, the function-field inclusion gives a
dominant rational map \(X\dashrightarrow W^{(p^r)}\).
The Frobenius twist has the same numerical cycle
dimensions and intersection numbers as \(W\).
Apply Theorem~\ref{thm:rational-domination} to both maps.
\end{proof}

\begin{corollary}
\label{cor:rd-stable-birational}
Stably birational smooth projective fourfolds over \(k\)
have the same value of \(\nu\).
\end{corollary}

\begin{proof}
If \(X\) is not uniruled, a dominant rational map
\(W\times\PP^r\dashrightarrow X\) is constant on the
general projective-space fibre. Otherwise the images
of lines in these fibres give a covering family of
rational curves on \(X\). The map therefore descends
to a dominant rational map \(W\dashrightarrow X\).

A stable birational equivalence gives such maps in
both directions. If neither fourfold is uniruled,
Theorem~\ref{thm:rational-domination} gives equality.
Exactly one fourfold cannot be uniruled: factor the
map to the nonuniruled target to obtain a dominant
rational map from a uniruled fourfold to it.
If both are uniruled, use the already established
vanishing \(\nu=0\) for uniruled fourfolds
\cite{LLinertia}.
\end{proof}

The theorem controls the numerical middle form once a
genuine dominant rational map is supplied.
It does not construct a source with vanishing defect
for an arbitrary fourfold, or identify numerical and
homological equivalence.

\section{Numerical faithfulness on point fibres}
\label{ps:section}

Throughout this section, $k$ is an algebraically closed field of
characteristic $p>0$. Chow groups have rational coefficients. If $Y$ is
smooth and projective, write
\[
 H^j_v(Y)=
 \begin{cases}
 H^j_{\text{ét}}(Y,\Q_\ell),&v=\ell\ne p,\\
 H^j_{\mathrm{crys}}(Y/W(k))[1/p],&v=p.
 \end{cases}
\]
We suppress Tate twists when discussing dimensions, vanishing, or
orthogonality. Cycle classes, pullbacks, products, and trace maps retain
their usual twists.

\begin{theorem}[Faithfulness for actual point support]
\label{ps:faithfulness}
Let $Y$ be a smooth projective integral fourfold, and let
$f:Y\longrightarrow B$ be a projective generically finite surjection onto
an integral projective fourfold. Let $Z\subset B$ be a finite set of closed
points and set $F=(f^{-1}Z)_{\mathrm{red}}$.
Suppose that $x\in\CH^2(Y)$ lies in the image of
$\CH_2(F)\longrightarrow\CH^2(Y)$. Then the following are equivalent:
\begin{enumerate}
\item $x$ is numerically trivial on $Y$;
\item $\operatorname{cl}_v(x)=0$ for every $v=\ell\ne p$ and for $v=p$;
\item $\operatorname{cl}_v(x)=0$ for at least one of these realizations.
\end{enumerate}
No separability hypothesis on $f$ and no restriction $p\ne2$ are imposed.
\end{theorem}

The support hypothesis is a condition on a Chow class. It permits a
supported representative obtained by rational equivalence. A numerical
class admitting a supported representative does not, by itself, give
support for the cohomology class of a chosen cycle. This distinction is
essential in the theorem.

\subsection{The cohomological formalism at the characteristic prime}
\label{ps:realizations}

We first record the precise formalism used over a finite field. For
$v=\ell$ we use geometric constructible complexes and the decomposition
theorem \cite{BBD}. For $v=p$ we use the geometric category underlying
arithmetic overholonomic complexes. The weight and semisimplicity theorems
of Abe--Caro \cite[Theorems~4.1.3, 4.2.3, 4.3.1 and~4.3.6]{AbeCaro}
give the corresponding decomposition of a pure proper direct image into
shifted semisimple perverse objects. The decomposition is taken after
forgetting Frobenius. We do not require Frobenius semisimplicity.

For clarity, the arithmetic category is normalized here in the same way
as the constructible category: its ordinary constant object is denoted
$\mathbf1_T$, ordinary inverse image preserves that object, and
$\mathbf1_T[\dim T]$ is perverse when $T$ is smooth. These conventions
also fix ordinary restriction to a closed subscheme. They are compatible
with rigid cohomology and, on smooth proper varieties, with rational
crystalline cohomology.

The role of duality in this last assertion is useful to spell out.
Let $a:T\longrightarrow\operatorname{Spec}k$ be the structural map and
let $\mathbb D_T$ be arithmetic duality. In arithmetic notation the
ordinary constant object is $a^+\mathbf1$, and ordinary inverse image is
$u^+=\mathbb D\,u^!\mathbb D$. The functor $\operatorname{sp}^{!}$ of
\cite[Corollary~9.2.6]{Lazda} takes arithmetic exceptional inverse image
to inverse image on constructible isocrystals. Consequently that
corollary alone must not be read as identifying $u^!$ with ordinary
restriction of constant cohomology. For a locally free isocrystal $E$ one
uses instead
\[
 \operatorname{sp}_{T!}E
   =\mathbb D_T\operatorname{sp}_{T+}(E^\vee).
\]
The proof of \cite[Theorem~10.0.2]{Lazda}, applied to the unit, identifies
ordinary rigid cohomology with the direct image of $a^+\mathbf1$ through
the chain
\[
 R\Gamma_{\mathrm{rig}}(T)
 \simeq R\operatorname{Hom}(\mathbb D_T\mathbf1_T,a^!\mathbf1)
 \simeq R\operatorname{Hom}(a^+\mathbf1,\mathbf1_T)
 \simeq a_+\mathbf1_T.
\]
The same duality calculation is natural for ordinary pullbacks.
The tensor compatibility in \cite[Corollary~9.2.7]{Lazda}, or the
equivalent computation of self-extensions by the de Rham complex,
identifies cup products. Duality reverses composition; the resulting
graded sign is immaterial for the even-degree products used below.
Finally, the functorial comparison of
\cite[Theorem~4.7 and formulas~(4.7.2)--(4.7.4)]{BerthelotRigid}, with
the closed immersion equal to the identity of a smooth proper variety,
identifies rigid and rational crystalline cohomology. Its construction
by de Rham complexes respects products.

All varieties entering this argument are quasi-projective and hence
admit immersions into smooth proper formal projective space, as required
for these comparisons. Localization, proper base change, duality, and
the perverse support conditions are used in the arithmetic category
itself. Comparisons of cycle classes and Gysin maps are needed only
between smooth varieties. In particular, no comparison-normalized cycle
map or trace on a singular fibre is assumed.

\subsection{A finite intersection criterion on an SNC model}
\label{ps:criterion-section}

Let $g:M\longrightarrow B$ be a projective generically finite surjection
from a smooth projective integral fourfold onto an integral projective
fourfold. Suppose that an effective ample Cartier divisor $A_B$ on $B$
has pullback
\begin{equation}
 N=g^*A_B=\sum_{i\in J}m_iY_i,\qquad m_i>0,
 \label{ps:snc-divisor}
\end{equation}
with strict normal crossing support. Let $Z\subset B$ be finite and
suppose that $F=(g^{-1}Z)_{\mathrm{red}}=\bigcup_{i\in I}Y_i$ for a
subset $I\subset J$. Fix an ample rational divisor $h$ on $M$.
Let $E_1,\ldots,E_r$ be all prime divisors on $M$ whose image under $g$
is a curve. This is a finite list: each such divisor is a
three-dimensional component above the closed locus where the fibres of
$g$ have dimension at least two.

\begin{proposition}[Finite tests]
\label{ps:finite-tests}
In this situation, let $z\in\CH^2(M)$ have an actual representative
supported on $F$. If
\begin{equation}
 \deg(z^2)=0,\qquad
 \deg(zhY_i)=0\quad(i\in I),\qquad
 \deg(zhE_j)=0\quad(1\le j\le r),
 \label{ps:finite-equalities}
\end{equation}
then $\operatorname{cl}_v(z)=0$ for every realization $v$ above.
\end{proposition}

We prove the proposition first over the algebraic closure of a finite
field, and then spread precisely the displayed finite diagram and
equalities. Two lemmas describe the only residual cohomological space
which the SNC calculation does not remove.

\begin{lemma}[Residual space]
\label{ps:residual}
Suppose that $g$ and $M$ are defined over a finite field. In either
geometric cohomological category choose one decomposition
\begin{equation}
 K=Rg_*\mathbf1_M[4]\simeq\bigoplus_i P_i[-i]
 \label{ps:decomposition}
\end{equation}
into semisimple perverse objects. For a finite point set $T\subset B$ put
\[
 R_T:H^4_v(M)\longrightarrow H^4_v((g^{-1}T)_{\mathrm{red}}),\qquad
 D_T=\im\bigl(H^4_{v,g^{-1}T}(M)\longrightarrow H^4_v(M)\bigr).
\]
With respect to this one fixed splitting, for every such $T$ one has
\begin{equation}
 D_T\cap\ker R_T\subset
 W:=H^1(B,P_{-1})\subset H^4_v(M),\qquad \dim W\le r.
 \label{ps:residual-bound}
\end{equation}
\end{lemma}

\begin{proof}
We may extend the coefficient field when applying semisimplicity; the
resulting dimension and vanishing assertions descend. At a general
point of a proper support of dimension $d$, the fibre dimension is at
most $3-d$. Indeed, its inverse image is a proper closed subset of the
integral fourfold $M$. A constituent of $P_i$ on that support is
generically a local system shifted by $d$, and its contribution is in
fibre-cohomology degree $4+i-d$. Thus
\[
 4+i-d\le2(3-d),\qquad i\le2-d.
\]
Duality gives $-i\le2-d$. Full-support constituents occur only in
$P_0$, since $g$ is generically finite. In particular there are no proper
three-dimensional supports; $P_{\pm1}$ have support of dimension at most
one; $P_{\pm2}$ are point-supported; and $P_i=0$ for $|i|>2$.

Compute support, global cohomology, and restriction using the fixed
splitting \eqref{ps:decomposition}. The degree-zero hypercohomology of
$K$ is $H^4_v(M)$. For $i>0$, the relevant support group is
$H^{-i}_T(B,P_i)=0$, because the costalk of a perverse object at a point
has no negative cohomology. For $i=0$, semisimplicity reduces the
degree-zero support contribution to direct point factors supported in
$T$: a simple factor with positive-dimensional support has no
point-supported subobject. On a direct point factor the
costalk-to-stalk map is injective. Hence this contribution cannot lie
in the kernel of restriction. The contribution for $i=-2$ has global
group $H^2(B,P_{-2})=0$, since $P_{-2}$ is point-supported. Only the
$i=-1$ term remains, proving the inclusion in
\eqref{ps:residual-bound}. Notice that the argument applies to all
finite $T$ without changing the splitting.

Duality gives
\[
 \dim W=\dim H^{-1}(B,P_1).
\]
On each curve support remove its singular points, intersections with
other supports, the point constituents, and the points with
three-dimensional fibre. This gives a disjoint union $U$ of smooth
curve opens such that $P_1|_U=V[1]$ for a geometrically semisimple local
system, or isocrystal, $V$. The negative-degree costalk vanishing at the
omitted points gives an injection
\[
 H^{-1}(B,P_1)\hookrightarrow H^0(U,V).
\]
The multiplicity of the unit in a geometrically semisimple $V$ agrees
with its multiplicity in $V^\vee$. Curve duality therefore gives
$\dim H^0(U,V)=\dim H_c^2(U,V)$.
The summand $P_1[-1]|_U=V$ of \eqref{ps:decomposition}, followed by
proper base change, gives
\begin{equation}
 \dim W\le\dim H_c^2(U,V)
 \le\dim H_c^6(g^{-1}U)\le r.
 \label{ps:top-bound}
\end{equation}
For the last inequality, every three-dimensional component of
$g^{-1}U$ closes to a different curve-image divisor $E_j$. Remove the
pairwise intersections and singular loci of these components, obtaining
disjoint smooth dense opens. The complement has dimension at most two
and contributes no compactly supported cohomology in degree six; each
smooth integral open threefold contributes one top-degree dimension.
This proves the inequality separately in each realization.
\end{proof}

\begin{lemma}[An algebraic basis of the residual space]
\label{ps:residual-basis}
In the setting of Lemma~\ref{ps:residual}, choose a very ample divisor
$H_B$ on $B$ whose representative contains none of the curves $g(E_i)$,
and put $L=g^*H_B$. Then the actual cycles
$LE_1,\ldots,LE_r$ have classes forming a basis of $W$. The rational
matrix
\begin{equation}
 M_{ij}=\deg(hLE_iE_j)
 \label{ps:residual-matrix}
\end{equation}
is negative definite over $\R$ and is invertible over each coefficient
field. If $r=0$, then $W=0$.
\end{lemma}

\begin{proof}
The representative of $LE_i$ is supported on fibres above finitely many
points of $H_B\cap g(E_i)$. Let $T$ be the union of these finite sets.
For any fixed finite $T$, another member of the same very ample system
avoids $T$. Its pullback trivializes the line bundle of $L$ on an open
neighbourhood of $g^{-1}T$ in the smooth variety $M$. Consequently the
ordinary restriction of $\operatorname{cl}_v(LE_i)$ to $g^{-1}T$ is
zero. Actual support puts the class in $D_T$, so
Lemma~\ref{ps:residual} puts all these classes in the same $W$.
This argument uses no comparison of divisor Chern classes on a singular
fibre.

On $N^1(M)_\R$ consider the symmetric form
\[
 Q(D,D')=\deg(hLDD').
\]
It has positive index at most one. To see this, replace $L$ by
$L+th$, $t>0$ rational, cut by sufficiently divisible ample
representatives of $h$ and $L+th$, and apply the surface index theorem.
Then let $t$ decrease to zero. The vector $L$ has positive square for
$Q$, because $g$ is generically finite and $H_B$ is ample. Also
$Q(L,E_i)=0$: two general hyperplanes from $B$ have empty intersection
with the curve $g(E_i)$, so $L^2|_{E_i}=0$. Thus $Q$ is negative
semidefinite on the span of the $E_i$.

This restriction is in fact negative definite. A nonzero effective
combination $D$ of the $E_i$ satisfies
\[
 Q(D,h)=\deg(h^2LD)>0.
\]
If such a $D$ had square zero, its orthogonality to the positive vector
$L$ and negative semidefiniteness on $L^\perp$ would put $D$ in the full
radical of $Q$, a contradiction. For $i\ne j$, the product $E_iE_j$
is effective and hence $Q(E_i,E_j)\ge0$. Split any nonzero signed
combination as $D_+-D_-$, where the two effective parts have no prime
component in common. Their supports may intersect, but the cross term
$Q(D_+,D_-)$ is nonnegative. The square of $D_+-D_-$ is strictly
negative. This proves the assertion about
\eqref{ps:residual-matrix}, including formal independence of the listed
prime-divisor classes.

Pairing the classes $LE_i$ against $hE_j$ now proves their linear
independence in every individual realization. Since
Lemma~\ref{ps:residual} gives $\dim W\le r$, they form a basis. Only
nonsingularity of the one rational matrix, not an ordering of any local
coefficient field or a comparison of different cohomological ranks, is
used in this last step.
\end{proof}

\subsection{The equality case over a finite field}
\label{ps:equality}

\begin{proof}[Proof of Proposition~\ref{ps:finite-tests} over
$\overline{\mathbf F}_p$]
Descend the finite diagram and cycles to a finite field, enlarging it
when necessary. The marked SNC calculation of
Lemma~\ref{lem:marked-snc}, applied with the fixed ample class $h$,
expresses $z$ as
\[
 z=\sum_i m_i(i_i)_*a_i,
\]
and corrects the rational divisors $a_i$ by antisymmetric edge divisors
without changing $z$ in Chow. On every selected double surface
$S_e\subset Y_i\cap Y_j$ the corrected difference
$\delta a_e=a_j|_{S_e}-a_i|_{S_e}$ is $h$-primitive. On an unselected
double surface a nonzero difference is perpendicular to a nonzero nef
pullback from $B$. The exact identity is
\begin{equation}
 \deg(z^2)=-\sum_{e=ij}m_im_j\deg_{S_e}((\delta a_e)^2).
 \label{ps:edge-identity}
\end{equation}
All summands on the right are nonnegative by surface index. Since their
sum is zero, every selected primitive difference is numerically zero
as a divisor on its smooth surface. Numerical and homological
equivalence for divisors then imply its vanishing in both types of
realization. For a marked component $Y_i$, the self-intersection formula
and $N|_{Y_i}=0$ give
\begin{equation}
 z|_{Y_i}
 =\sum_{j,e=ij}m_j(j_e)_*
       \bigl(a_j|_{S_e}-a_i|_{S_e}\bigr).
 \label{ps:component-restriction}
\end{equation}
Every edge in this formula is selected. Ordinary smooth Gysin therefore
shows that $\alpha:=\operatorname{cl}_v(z)$ restricts to zero on every
marked $Y_i$.

The closed-cover spectral sequence for the SNC union $F$ has terms
given by the cohomology of its smooth proper multiple intersections.
Its degree-four restriction kernel
\[
 \ker\left(H^4_v(F)\longrightarrow
              \bigoplus_{i\in I}H^4_v(Y_i)\right)
\]
has weights at most three: all terms of positive simplicial degree
contributing to degree four have cohomological degree at most three.
The image of the pure weight-four group $H^4_v(M)$ in $H^4_v(F)$ has
weight four. Frobenius equivariance, without Frobenius semisimplicity,
therefore gives $R_Z\alpha=0$.

Localization and Verdier duality on the smooth proper fourfold give
\begin{equation}
 D_Z=(\ker R_Z)^\perp
 \label{ps:duality-support}
\end{equation}
for the middle Poincare pairing. Actual support implies
$\alpha\in D_Z$. Here is a direct verification which also avoids any
singular cycle-class comparison at $p$. Represent $z$ by supporting
surfaces inside $F$, choose smooth alterations of those surfaces, and
divide their pushforwards by their positive degrees. If a class belongs
to $\ker R_Z$, its pullback to each such smooth alteration is zero.
The smooth projection formula then makes its pairing with $\alpha$
zero. Equation~\eqref{ps:duality-support} proves the assertion.
Thus
\[
 \alpha\in D_Z\cap\ker R_Z\subset W.
\]
By Lemma~\ref{ps:residual-basis}, write
$\alpha=\sum_i c_i\operatorname{cl}_v(LE_i)$.
The tests $\deg(zhE_j)=0$ in
\eqref{ps:finite-equalities} give $M(c_i)_i=0$.
The matrix \eqref{ps:residual-matrix} is invertible, hence
$\alpha=0$. The proof used only the actual support, the fixed geometry,
and the finite equalities \eqref{ps:finite-equalities}.
\end{proof}

\subsection{Spreading the finite criterion}
\label{ps:spreading}

\begin{proof}[Completion of the proof of Proposition~\ref{ps:finite-tests}]
We now work over an arbitrary algebraically closed $k$ of characteristic
$p$. Construct the entire SNC diagram, the ample class $h$, the actual
supported representative of $z$, and the full list $E_1,\ldots,E_r$
over this field first. All these objects descend to a finitely generated
subfield of $k$. Choose a smooth geometrically integral affine model
$S$ of that field over a finite field. After shrinking $S$, spread the
data so that the following conditions hold on every geometric fibre:
\begin{enumerate}
\item $\mathcal M\longrightarrow S$ is smooth and projective, with
geometrically integral four-dimensional fibres; the morphism
$\mathcal g:\mathcal M\longrightarrow\mathcal B$ is projective,
generically finite, and surjective on each fibre;
\item the divisor identity \eqref{ps:snc-divisor} holds, every indicated
boundary intersection is smooth over $S$, the specified components
are geometrically integral, and the marked union is exactly the
reduced inverse image of the spread finite point set;
\item $h$ is ample on every fibre, the finitely many supporting cycles
are flat over $S$, the requisite Chow identities hold fibrewise, and
all equalities \eqref{ps:finite-equalities} persist;
\item the specified $\mathcal E_i$ are exactly the curve-image prime
divisors in each geometric fibre.
\end{enumerate}
The first three assertions follow from spreading finitely many equations
and rational equivalences, generic flatness, and openness, followed by
constancy of the displayed intersection numbers. For the last assertion
one must retain the complete geometric exceptional locus. Spread the
closed locus where $\mathcal g$ has fibre dimension at least two and
all three-dimensional components of its inverse image, including those
with point image. Preserve their image dimensions and geometric
integrality and keep them distinct. After their removal, the remaining
part has dimension at most two on the generic fibre; constructibility
of fibre dimension permits a further shrinking for which this remains
true on every geometric fibre. No new curve-image divisor can then
occur. Thus this step is a condition on one finite diagram; it does
not assert that numerical triviality against every new special-fibre
cycle specializes.

Choose a closed point $s\in S$. Its residue field is finite. The proof
already given applies to its geometric fibre, using exactly
\eqref{ps:finite-equalities}, and kills the class of $z_s$ in every
asserted realization. Extend the constant finite field if needed and
base change the entire family to the original $k$. The variety $S_k$
is smooth and connected. The embedding of the original field of
definition in $k$ defines a closed $k$-point $t\in S_k$, even though its
image in $S$ may be generic. A geometric point above $s$ also defines
a closed $k$-point $s_k\in S_k$. The fibres at these two points are the
original $M$ and the finite-field fibre extended to $k$.

For $\ell\ne p$, the relative cycle class is a global section of the
lisse sheaf $R^4\pi_*\Q_\ell(2)$ for the smooth proper family
$\pi:\mathcal M_k\longrightarrow S_k$. A global section on a connected
base is determined by its value at one geometric point. Its value at
$s_k$ is zero, hence so is its value at $t$.

For the crystalline assertion we use faithful evaluation for
isocrystals, rather than a comparison of ranks at different primes.
By \cite[Propositions~2.1, 3.2 and~4.1]{MorrowDirect},
\[
 \mathcal E=R^4\pi_{\mathrm{crys}*}
          \cO_{\mathcal M_k/W(k)}
\]
is an $F$-isocrystal up to isogeny, with the required smooth and
perfect-field base changes and with the expected crystalline fibres.
For any smooth connected base over a perfect field, evaluation of
isocrystals at a closed point is faithful
\cite[Lemma~4.2]{MorrowDirect}. Equivalently, a global section taken
before rationalization is determined, after inverting $p$, by its
value at that point. This is the faithful-evaluation consequence of
the isocrystal theory; it does not assume a variational Tate conjecture.

The relative class under consideration is indeed such a section.
The total space $\mathcal M_k$ is smooth and quasi-projective. Write its
flat supporting cycle as $\sum_a c_a[\mathcal Z_a]$.
Each coherent sheaf $\cO_{\mathcal Z_a}$ admits a finite resolution by
vector bundles. Flatness over $S_k$ ensures that restricting this
resolution to any fibre remains exact. Therefore the total crystalline
class
\[
 \eta=\sum_a c_a\operatorname{ch}_2(\cO_{\mathcal Z_a})
       \in H^4_{\mathrm{crys}}(\mathcal M_k/W(k))[1/p]
\]
restricts on each smooth fibre to precisely the codimension-two class
of the corresponding cycle. Its Leray edge image belongs to
\begin{equation}
 H^0_{\mathrm{crys}}(S_k/W(k),\mathcal E)[1/p].
 \label{ps:crystalline-section}
\end{equation}
The restriction to a fibre factors through this edge map and the
evaluation map, with global sections taken before rationalization
\cite[Remark~1.1]{MorrowVariational}. Evaluation at $s_k$ is zero.
Faithfulness makes the section \eqref{ps:crystalline-section} zero,
so evaluation at $t$ is zero as well. This proves the crystalline
assertion and completes the finite-test proposition.
\end{proof}

\subsection{Descent to the original fourfold}

\begin{proof}[Proof of Theorem~\ref{ps:faithfulness}]
Suppose that $x$ is numerically trivial and has actual support on
$F=(f^{-1}Z)_{\mathrm{red}}$. Choose an effective ample Cartier divisor
$A_B$ through $Z$. Blow up the inverse-image ideal of $Z$ on $Y$, and
apply alteration with boundary to the entire inverse image of $A_B$
\cite{deJong}. We obtain a smooth integral projective $M$ and a
generically finite map $q:M\longrightarrow Y$ of positive degree such
that $g=fq$ has an SNC divisor as in \eqref{ps:snc-divisor}, and
$(g^{-1}Z)_{\mathrm{red}}$ is a union of its components. The preliminary
blowup makes the point inverse image a divisor; alteration with the
whole boundary preserves this marked union.

Put $z=q^*x$ in the Chow ring of the smooth $M$. Refined pullback and
Chow localization give an actual representative supported on
$(g^{-1}Z)_{\mathrm{red}}$. For every complementary cycle $a$ on $M$,
the projection formula gives
\[
 \deg(za)=\deg(xq_*a)=0.
\]
Thus $z$ is numerically trivial. Fix any ample $h$ on $M$ and list all
curve-image divisors for $g$. The finite equalities
\eqref{ps:finite-equalities} hold, so
Proposition~\ref{ps:finite-tests} gives $\operatorname{cl}_v(z)=0$ at
every place. The degree identity for the generically finite morphism
between smooth projective varieties gives
\[
 q_*q^*\operatorname{cl}_v(x)=(\deg q)\operatorname{cl}_v(x).
\]
Since $\deg q>0$ is invertible in the coefficient fields, all these
classes vanish. This includes purely inseparable contributions to
$\deg q$.

Conversely, a zero cycle class in any one realization has zero pairing
with every complementary algebraic cycle, by multiplicativity of the
cycle map and its compatibility with degree. It is therefore numerically
trivial. The equivalence follows.
\end{proof}

\subsection{Common relations and one Chow idempotent}

\begin{corollary}[Common relations]
\label{ps:relations}
Under the hypotheses of Theorem~\ref{ps:faithfulness}, let
$x_1,\ldots,x_a$ be actual $F$-supported rational cycles and put
\[
 K_{\Q}=\ker\bigl(\Q^a\longrightarrow N^2(Y),\
                    (c_i)\longmapsto\sum_i c_i[x_i]\bigr).
\]
For every coefficient field $K_v$ of a realization considered above,
\[
 \ker\bigl(K_v^a\longrightarrow H^4_v(Y),\
                 (c_i)\longmapsto\sum_i c_i\operatorname{cl}_v(x_i)\bigr)
       =K_{\Q}\otimes_{\Q}K_v.
\]
\end{corollary}

\begin{proof}
Every rational vector in $K_{\Q}$ gives an actual supported numerically
zero cycle, so Theorem~\ref{ps:faithfulness} proves one inclusion and
then its extension by scalars. For the other, choose finitely many
actual complementary rational cycles separating the numerical span of
the $x_i$. This is possible by the definition and finite dimensionality
of numerical equivalence. Their rational intersection matrix has kernel
$K_{\Q}$. Every realized relation pairs to zero against these cycles,
so it lies in the scalar extension of that kernel. No common rational
basis of ambient cohomology has been chosen or assumed.
\end{proof}

\begin{corollary}[A common projector for supported algebraic classes]
\label{ps:projector}
Let
\[
 V_F=\im\bigl(\CH_2(F)\longrightarrow N^2(Y)\bigr).
\]
There is a single rational Chow correspondence
$\Pi_F\in\CH^4(Y\times Y)$ satisfying
$\Pi_F\circ\Pi_F=\Pi_F$ in the Chow correspondence ring such that,
in each realization, its image in degree four is exactly the
coefficient-field span of actual $F$-supported algebraic cycle classes.
It acts as the identity on that span and as zero in all other degrees.
\end{corollary}

\begin{proof}
Choose actual supported rational cycles $v_1,\ldots,v_b$ whose
numerical classes are a basis of $V_F$. The perfect numerical middle
pairing on $N^2(Y)$ supplies actual rational cycles
$\gamma_1,\ldots,\gamma_b$ on $Y$ such that
$\deg(\gamma_i v_j)=\delta_{ij}$. With the first factor as input, set
\begin{equation}
 \Pi_F=\sum_{i=1}^b\gamma_i\times v_i.
 \label{ps:projector-formula}
\end{equation}
Composition of two decomposable correspondences integrates the middle
product $v_i\gamma_j$. The displayed pairing identities therefore give
$\Pi_F^2=\Pi_F$ in rational Chow, not merely after realization.

For an actual supported cycle $x$, the cycle
\[
 \Pi_{F*}x=\sum_i\deg(\gamma_i x)v_i
\]
has the same numerical class as $x$. Their difference is still actually
$F$-supported and is numerically trivial, so its class vanishes at every
place by Theorem~\ref{ps:faithfulness}. This proves that the same
correspondence fixes every supported class. Its image is visibly
contained in their span, and scalar extension gives equality of the
images. Its decomposable codimension-two factors show that all other
cohomological degrees are killed.
\end{proof}

The correspondence \eqref{ps:projector-formula} need not be
self-adjoint: the dual cycles $\gamma_i$ need not have support in $F$.
It is an actual Chow idempotent with the asserted realized image; it
is not asserted to fix supported cycles in Chow. It also makes no
claim to be a primitive projector on all of $H^4_v(Y)$.

\section{Strict positivity for primitive cycles on SNC point fibres}
\label{ps:positivity-section}

Retain the SNC model \eqref{ps:snc-divisor}, its marked point-fibre
union $F$, and the fixed ample class $h$ on $M$. Write
\[
 V_F=\im\bigl(\CH_2(F)\longrightarrow N^2(M)\bigr),\qquad
 P_h^2(M)=\ker\bigl(h:N^2(M)\longrightarrow N^3(M)\bigr).
\]

\begin{theorem}[Strict supported positivity]
\label{ps:snc-positive}
The intersection form $q(u,u')=\deg(uu')$ is positive definite on
$V_F\cap P_h^2(M)$ and on its scalar extension to $\R$.
More precisely, if an actual $F$-supported rational cycle $z$ satisfies
$hz=0$ in $N^3(M)$ and has a nonzero class in at least one realization
$H^4_v(M)$, then $\deg(z^2)>0$.
\end{theorem}

\begin{proof}
The condition $hz=0$ implies
$\deg(zhY_i)=0$ for all marked components, so the marked SNC calculation
in Lemma~\ref{lem:marked-snc} gives $\deg(z^2)\ge0$.
Suppose equality holds. The same primitivity condition gives
$\deg(zhE_j)=0$ for every curve-image divisor of $g$.
All finite tests \eqref{ps:finite-equalities} therefore hold on this
very same SNC model, with this very same ample $h$.
Proposition~\ref{ps:finite-tests} makes the class of $z$ zero in every
realization and hence makes its numerical class zero.
Consequently every nonzero rational vector of
$V_F\cap P_h^2(M)$ has strictly positive square. The matrix of this
restricted form is rational. Nonnegativity on rational vectors gives
nonnegativity on real vectors; a nonzero real radical would, for a
rational matrix, contain a nonzero rational vector. Thus the form is
positive definite over $\R$ as well. The more precise assertion follows
from the same equality argument.
\end{proof}

The SNC model and its polarization in this theorem are part of the
hypotheses. If a new alteration is taken, the pullback of $h$ is in
general only nef. Replacing it by an ample class can change
primitivity. The proof therefore does not descend this strict
positivity statement to an arbitrary non-SNC point fibre with a
previously fixed polarization.

\section{Quantitative costs of a prescribed contraction}
\label{sec:contraction-cost}

We study the change in the middle intersection square when a finite
collection of surfaces is made point-supported. A subsequent surface
blowup can cancel the first change. Under explicit quantitative
hypotheses, however, one entire round of designated surface blowups
retains a positive cost for every nonzero primitive target. The
estimate allows all actual point-supported corrections on that model
and every ample real polarization.

Throughout this section, $X$ is a smooth projective integral fourfold
over an algebraically closed field of characteristic $p>0$, and $H$
is very ample. Numerical groups have rational coefficients unless
extended to $\R$. Products of total codimension four denote degrees.
A cycle is point-supported for a proper morphism if its support lies
over a finite set of closed points.

\subsection{The contraction and its first cost}

Let $S_1,\ldots,S_n\subset X$ be distinct smooth integral surfaces
with pairwise finite intersections. Set
\begin{equation}\label{cc:initial-data}
 v=H^4,\qquad D_i=H^2S_i,\qquad N_i=N_{S_i/X},\qquad
 a_i=\deg_{S_i}(Hc_1(N_i)),\qquad n_{ij}=S_iS_j.
\end{equation}
Choose $d>0$ such that $I_{\cup_iS_i}((d-1)H)$ is generated.
A general $T\in|dH|$ avoids the pair-intersection points and cuts
disjoint smooth integral curves $C_i$ on the $S_i$. Write
\begin{equation}\label{cc:curve-blowup}
 \pi:Y=\operatorname{Bl}_{\coprod_iC_i}X\longrightarrow X,
 \qquad L=d\pi^*H-\sum_iE_i,\qquad A_i=\widetilde S_i.
\end{equation}

\begin{lemma}\label{cc:specified-contraction}
The degree-$dH$ ideal sections, together with the section defining
$T$, generate $I_{\cup_iC_i}(dH)$ and define a generated subsystem
of $L$. Its morphism $g:Y\to B$ to a projective integral image is
generically finite. All $A_i$ map to one point, and every other
fibre is zero-dimensional. Thus the $A_i$ are all the irreducible
point-supported surfaces. Moreover $A_i\simeq S_i$ and
\begin{equation}\label{cc:normal-and-first-form}
 \begin{gathered}
 N_{A_i/Y}=N_i(-dH),\qquad \delta_i=d^2D_i-da_i,\\
 \left(\sum_i c_iA_i\right)^2
 =\left(\sum_i c_iS_i\right)^2+\sum_i c_i^2\delta_i.
 \end{gathered}
\end{equation}
The coefficients may be real.
\end{lemma}

\begin{proof}
At a point of $C_i$, choose regular parameters with
$I_{S_i}=(u,w)$ and $I_{C_i}=(u,w,t)$, where $t$ defines $T$.
The ideal sections and $t$ generate this ideal. Away from the
centres, generation follows either from the surface ideal or from
the nonvanishing of $t$. The blowup makes the ideal invertible,
giving the asserted generated subsystem.

On the exceptional plane, the first jets of the ideal sections span
$U,W$, while $t$ supplies the coordinate $T$. The plane is therefore
mapped linearly and injectively. Its direction $[0:0:1]$ belongs to
$A_i$. On $A_i$ the ideal sections vanish and the section of $T$
is nonzero after removal of the exceptional factor. All $A_i$
therefore have the same image.

Outside this special locus, products of sections of
$I_{\cup S_i}((d-1)H)$ and of $H$ give a nonzero rank-one
evaluation tensor. Its second factor recovers the point of $X$.
At an exceptional point outside $A_i$, the first-jet evaluation in
the $(u,w)$ directions is nonzero, so the same argument applies.
The linear embedding of the exceptional plane then separates the
points over the recovered point of $X$. Thus there are no other
positive-dimensional fibres.

The blowup of $S_i$ in its Cartier divisor $C_i$ is $S_i$ itself.
In the $t$-chart the normal coordinates are $u/t,w/t$, proving the
normal-bundle formula. The rank-two Chern formula gives its second
Chern class as $c_2(N_i)-dHc_1(N_i)+d^2H^2$. No centre meets any
other surface, so mixed intersections are unchanged. This proves
\eqref{cc:normal-and-first-form}.
\end{proof}

\begin{proposition}[First-level cost]\label{cc:first-cost}
If $a_i\le(1-\epsilon)dD_i$ for a fixed $\epsilon>0$, then
\begin{equation}\label{cc:first-cost-bound}
 \sum_i c_i^2\delta_i\ge
 \frac\epsilon v\left(\sum_i|c_i|D_i\right)^2.
\end{equation}
\end{proposition}

\begin{proof}
The curve-blowup formulas give $\pi_*E_i=\pi_*E_i^2=0$ and
$\pi_*E_i^3=[C_i]$. Since $L$ and $\pi^*H$ are nef,
\begin{equation}\label{cc:first-capacity}
 0\le\pi^*HL^3=d^3v-d\sum_iD_i,
 \qquad \sum_iD_i/d^2\le v.
\end{equation}
Now $\delta_i\ge\epsilon d^2D_i$, and weighted Cauchy--Schwarz
gives \eqref{cc:first-cost-bound}.
\end{proof}

\begin{lemma}[A fixed numerical test]\label{cc:bounded-test}
For every $T_0\in\N^2(X)$ there is $C_{T_0}>0$ such that
\begin{equation}\label{cc:test-bound}
 |T_0S|\le C_{T_0}H^2S
\end{equation}
for every smooth integral surface $S\subset X$.
\end{lemma}

\begin{proof}
Choose a Chow representative of $T_0$. The rational Chern character
and positive twists express it as a finite rational combination of
second Chern classes of generated bundles and products of generated
line classes. This follows from $\operatorname{ch}_2=c_1^2/2-c_2$
and the twist formulas; see \cite{Fulton}. For a generated bundle
$V$, degeneracy loci on $S$ give $c_2(V)S\ge0$, while the nef
tautological class and the projective-bundle Segre formula give
$(c_1(V)^2-c_2(V))S\ge0$. If $mH-c_1(V)$ is nef, then
\begin{equation}\label{cc:generated-test-bound}
 0\le c_2(V)S\le c_1(V)^2S\le m^2H^2S.
\end{equation}
Products of generated line classes satisfy the analogous estimate.
Sum the finitely many bounds with absolute coefficient values.
No positivity assumption on the middle pairing is involved.
\end{proof}

\begin{corollary}\label{cc:first-fixed-target}
Fix nonzero $x\in\N^2(X)$ and a test $T_0$ with $xT_0\ne0$.
For configurations in Proposition~\ref{cc:first-cost} with
$\sum_i c_i[S_i]=x$, the first cost is at least
\begin{equation}\label{cc:first-target-gap}
 \frac{\epsilon|xT_0|^2}{vC_{T_0}^2}>0.
\end{equation}
For primitive $x$, the same holds for pushdowns $x+\lambda H^2$
with $T_0$ chosen primitive.
\end{corollary}

\begin{proof}
The numerical middle pairing is perfect, and its primitive summand
is nondegenerate by the divisor index theorem. Thus the tests exist;
a primitive test is orthogonal to $H^2$. Equation
\eqref{cc:test-bound} gives $|xT_0|\le C_{T_0}\sum_i|c_i|D_i$,
and \eqref{cc:first-cost-bound} concludes. The target here is
numerically nonzero, not a numerical zero with nonzero realization.
\end{proof}

\subsection{Different degrees and shared centres}

\begin{proposition}\label{cc:different-degrees}
Suppose disjoint smooth curves $C_i\in|d_iH|_{S_i}$ avoid the
other surfaces, and assume
\begin{equation}\label{cc:surface-proportionality}
 H[S_i]=(D_i/v)H^3\quad\text{in }\N^3(X).
\end{equation}
If a nonconstant morphism from their blowup to a projective variety
contracts every $A_i$, then
\begin{equation}\label{cc:different-capacity}
 \sum_iD_i/d_i^2\le v.
\end{equation}
Consequently \eqref{cc:first-cost-bound} holds with
$\delta_i=d_i^2D_i-d_ia_i$ whenever
$a_i\le(1-\epsilon)d_iD_i$. Only combinations of the specified
$A_i$ are controlled by this variant.
\end{proposition}

\begin{proof}
Pull back a very ample divisor from the image, writing its class
$B=\pi^*M-\sum b_iE_i$. Exceptional lines give $b_i\ge0$ and
contraction gives $M|_{S_i}=b_id_iH$. This tests nonnegatively on
the centre curves; strict transforms test the remaining curves.
Hence $M$ is nef. Put $t=MH^3/v$. The proportionality assumption
gives $b_id_i=t$. If $t=0$, nefness makes $M$ numerically zero,
and all $b_i=0$, contradicting nonconstancy. Thus $t>0$.
The blowup and Khovanskii--Teissier formulas give
\begin{equation}\label{cc:different-degree-computation}
 0\le\pi^*HB^3=HM^3-t^3\sum_iD_i/d_i^2,
 \qquad HM^3\le vt^3.
\end{equation}
This proves the capacity estimate and hence the cost inequality.
An arbitrary contraction in this statement can have additional
point-supported surfaces.
\end{proof}

\begin{lemma}\label{cc:shared-centre}
Suppose $I_S((d-1)H)$ is generated. If an integral surface $S'$
contains $C\subset S$ as an effective Cartier divisor with
$\cO_{S'}(C)=\cO_{S'}(dH)$, then $S'=S$.
\end{lemma}
\begin{proof}
Every degree-$(d-1)H$ equation of $S$ restricts to a section of
$\cO_{S'}(-H)$, hence to zero. The generated ideal vanishes on
$S'$, and equality follows from dimension and integrality.
\end{proof}

The Cartier $dH$ condition is on $S'$, not just on $S$. The weaker
condition would fail: in $\PP^4$ take a plane $S$, a smooth
degree-$d$ plane curve $C$, and a general degree-$d$ surface
$S'\ne S$ through $C$ inside a $\PP^3$ containing $S$.
This lemma is not used in the second-level estimate.

\subsection{Cancellation after a further modification}

Let $f:W\to Y$ blow up a smooth surface $A$, with exceptional
divisor $j:F\hookrightarrow W$ and projection $p:F\to A$.
Use the lines convention $F=\PP_A(N')$, $N'=N_{A/Y}$, and
$\xi'=c_1(\cO_F(1))$. The normal bundle of $F$ is $\cO_F(-1)$.

\begin{proposition}[A one-centre exact minimum]\label{cc:one-centre-minimum}
Let $h=f^*M-tF$ be ample, $t>0$, and put
$B=M|_A/t-c_1(N')$. If $B^2>0$, then for fixed
$\beta\in\N^2(Y)_{\R}$ the minimum over
$\alpha=f^*\beta+j_*p^*U$ satisfying $\alpha hF=0$ is
\begin{equation}\label{cc:one-centre-value}
 \min_U\alpha^2=\beta^2-\frac{(\beta A)^2}{B^2}.
\end{equation}
\end{proposition}
\begin{proof}
The excess identity is $f^*A=j_*(\xi'+p^*c_1(N'))$, so
$hF/t=f^*A+j_*p^*B$. The constraint is $UB=\beta A$ and the
square is $\beta^2-U^2$. The surface index theorem gives
$U^2\le(UB)^2/B^2$, with equality at $U=(\beta A/B^2)B$.
\end{proof}

\begin{proposition}[An actual cancellation which is not primitive]
\label{cc:quadric-example}
In every positive characteristic a further surface blowup can
cancel the entire first cost, even with $\alpha hF=0$, without
producing a fully primitive class.
\end{proposition}
\begin{proof}
Take
\begin{equation}\label{cc:quadrics}
 X=(x_0x_1+x_2x_3+x_4x_5=0)\subset\PP^5,
 \qquad S=X\cap(x_4=x_5=0).
\end{equation}
Their gradients prove smoothness, including in characteristic two.
Thus $X=Q^4$, $S=Q^2\simeq\PP^1\times\PP^1$, and $S=H^2$.
Write $H=a+b$ on $S$. Choose $d\ge3$ in
\eqref{cc:curve-blowup}, set $l=d-1$, and blow up $A$. Then
\begin{equation}\label{cc:quadric-normal}
 N'=\cO_S(-lH)^{\oplus2},\quad A^2=2l^2,
 \quad F=S\times\PP^1,
 \quad \xi'=\zeta+lH.
\end{equation}
Here $\zeta$ comes from the last projective line. Put
\begin{equation}\label{cc:quadric-polarization}
 e=\frac{l}{2l^2-1},\qquad
 h=f^*\bigl(mL-E+(1+e)\pi^*H\bigr)-F,
 \qquad U=la+(l-1/l)b.
\end{equation}
On $F$, $h=\zeta+eH$ is ample. Every positive-dimensional fibre
of $gf$ lies in $F$, so the part independent of $m$ is relatively
ample. For sufficiently large $m$, $h$ is ample.
Here $B=(l+e)H$, $UB=2l^2$, and the excess formula gives
\begin{equation}\label{cc:quadric-cycle}
 \alpha=f^*A+j_*p^*U=j_*(\zeta-b/l),\qquad
 \alpha hF=0,\qquad \alpha^2=2=S^2.
\end{equation}
This is a rational combination of actual surfaces over the same
point. Its first-level cost $2l^2-2$ has been cancelled. However,
\begin{equation}\label{cc:quadric-nonprimitive}
 \alpha h f^*\pi^*H=2e-1/l
 =\frac1{l(2l^2-1)}>0.
\end{equation}
Thus $\alpha$ is not primitive; its pushdown $H^2$ also has zero
primitive projection. For these data the exact minimum in
\eqref{cc:one-centre-value} is $2-1/(2l^2)<2$, so the displayed
cycle is not its optimizer.
\end{proof}

\subsection{The second-level hypotheses and theorem}

Assume now that the $S_i$ meet pairwise transversely, with no triple
intersection, and satisfy \eqref{cc:surface-proportionality}. Define
\begin{equation}\label{cc:second-data}
 \begin{gathered}
 P=(n_{ij}),\qquad D=(D_i),\qquad J=P-DD^{\mathsf t}/v,\\
 \Delta_i=4n_{ii}-\deg_{S_i}c_1(N_i)^2,\qquad
 \eta_i=\max\{\Delta_i/12,-\Delta_i/4\}.
 \end{gathered}
\end{equation}
Impose
\begin{equation}\label{cc:small-gram}
 |J_{ij}|\le\frac{D_iD_j}{20v},\qquad a_i\le\frac{dD_i}{20},
\end{equation}
and, whenever $\Delta_i\ne0$,
\begin{equation}\label{cc:discriminant-condition}
 \frac{|\Delta_i|}{4}+\frac{3D_i^2}{50v}
 \le\frac d{10}\sqrt{D_i\eta_i}.
\end{equation}
A zero-discriminant index is permitted only if
$[S_i]=(D_i/v)H^2$ numerically. We call these indices auxiliary;
their rows and columns in $J$ vanish. Terminating decimals below
always denote exact rational numbers.

For any subset $I$, blow up the strict transforms of the $A_i$,
$i\in I$, successively in any order. Write $f:W\to Y$ for the
result and $F_i$ for its exceptional divisors on the final space.

\begin{theorem}[Uniform second-level cost]\label{cc:second-cost}
Under \eqref{cc:small-gram}--\eqref{cc:discriminant-condition},
let $h$ be any ample real divisor on $W$, and let
$\alpha\in\N^2(W)_{\R}$ have an actual real point-supported
representative for $gf$. Suppose
\begin{equation}\label{cc:exceptional-orthogonality}
 \alpha hF_i=0\qquad(i\in I).
\end{equation}
Write the actual pushdown of this representative as
$\sum_i c_i[S_i]$. Then
\begin{equation}\label{cc:uniform-second-bound}
 \alpha^2\ge c^{\mathsf t}Jc+
 \frac1{6v}\left(\sum_{\Delta_i\ne0}|c_i|D_i\right)^2.
\end{equation}
The first term is the square of the fully primitive projection of
the pushdown. The coefficients are those of the actual support
decomposition, not an arbitrary numerical expression for its class.
\end{theorem}

We prove this theorem after identifying the entire correction space
and its exact constrained minimum.

\begin{lemma}[The stronger capacity bound]\label{cc:second-capacity}
In the second-level setting,
\begin{equation}\label{cc:second-capacity-formula}
 0\le d^3v-3d\sum_iD_i+\sum_i a_i,
 \qquad \sum_iD_i/d^2\le v/2.95.
\end{equation}
\end{lemma}
\begin{proof}
For this calculation, successively blow up the original surfaces
$S_i$ in $X$. At a transverse meeting, their independent coordinate
ideals have intersection equal to their product. The union ideal
therefore becomes $\cO(-\sum E_i^{\rm surf})$, and its generation
in degree $dH$ makes $dH-\sum E_i^{\rm surf}$ nef. The
surface-blowup formulas, intersected with $H$, give the first
expression in \eqref{cc:second-capacity-formula}. Mixed exceptional
terms are over pair-intersection points, where $H$ vanishes.
Finally $a_i\le dD_i/20$ gives the capacity bound.
\end{proof}

\begin{lemma}[All supported correction classes]\label{cc:complete-support}
Let $j_i:F_i\hookrightarrow W$, and let $p_i:F_i\to S_i$ include
the projection through the point blowup of $S_i$ at its intersections
with the other chosen surfaces. Every point-supported class has
an expression
\begin{equation}\label{cc:support-decomposition}
 \alpha=f^*\sum_i c_iA_i+
 \sum_{i\in I}j_{i*}p_i^*U_i+
 \sum_{\substack{i<j,\ i,j\in I\\p\in S_i\cap S_j}}
 r_{ij,p}Q_{ij,p},\qquad U_i\in\N^1(S_i)_{\R}.
\end{equation}
The three parts are orthogonal. The divisor summands for different
$i$ are orthogonal, as are the distinct $Q$ classes. Their forms are
\begin{equation}\label{cc:support-form}
 G=\diag(\delta_i)+P,\qquad
 -\bigoplus_{i\in I}\N^1(S_i),\qquad +\operatorname{Id}.
\end{equation}
\end{lemma}
\begin{proof}
At a transverse double point, the two blowups are locally the
product of the blowups of two plane origins. Thus
$Q_{ij,p}=F_i\cap F_j\simeq\PP^1\times\PP^1$ has normal bundle
$\cO(-1,0)\oplus\cO(0,-1)$, and $Q_{ij,p}^2=+1$.
Let $\rho_i:S_i^\sharp\to S_i$ blow up the intersections with
all the other chosen centres. Then $F_i$ is the projective bundle
of lines in $\rho_i^*N_i(-dH)$, with normal $\cO_{F_i}(-1)$.

By Lemma~\ref{cc:specified-contraction}, all supported surfaces
are unblown transforms or divisors on these exceptional threefolds.
The projective-bundle and surface-point-blowup formulas generate
their divisor classes by original-surface divisors, point-exceptional
curves, and the tautological class. The excess formula is
\begin{equation}\label{cc:surface-excess}
 f^*A_i=j_{i*}\bigl(\xi_i'+p_i^*c_1(N_i(-dH))\bigr).
\end{equation}
It replaces the tautological generator by $f^*A_i$. The remaining
point-exceptional classes give the $Q_{ij,p}$. An unblown $A_j$
meets the centres transversely and has strict transform equal to
its pullback class.

Projection makes the pullback part orthogonal to the exceptional
parts. Original-surface divisors have zero degree on point-exceptional
curves, so they have zero cross pairings with the $Q$ classes and
with the other divisor blocks. The normal $\cO(-1)$ produces the
negative surface-divisor forms. Distinct $Q$ surfaces are disjoint
because there are no triple intersections. Their squares are $+1$.
Together with \eqref{cc:normal-and-first-form}, these observations
prove the complete form \eqref{cc:support-form}.
\end{proof}

Write $h=f^*M-\sum_{i\in I}t_iF_i$. Its degree on a general
exceptional line gives $t_i>0$. Identifying $A_i$ with $S_i$, put
\begin{equation}\label{cc:exceptional-data}
 T_i=dH-\tfrac12c_1(N_i),\quad Z_i=M|_{A_i}/t_i+T_i,
 \quad B_i=T_i+Z_i,
 \quad k_i=\sum_{\substack{j\in I\\j\ne i}}(t_j/t_i)^2n_{ij}.
\end{equation}
Let $C$ have one column per pair-intersection point with both
indices in $I$, with entries $t_j/t_i$ and $t_i/t_j$ in rows
$i,j$. A subscript $I$ on a matrix with $n$ rows selects these rows.
The cycle identity, the constraints, and their matrix are
\begin{align}
 hF_i/t_i&=f^*A_i+j_{i*}p_i^*B_i
             -\sum_{j,p}(t_j/t_i)Q_{ij,p},
             \label{cc:constraint-cycle}\\
 U_iB_i&=(G_Ic-Cr)_i,\label{cc:constraint-linear}\\
 R&=\diag_I(B_i^2)-CC^{\mathsf t}
   =\diag_I(B_i^2-k_i)-(P_{\rm off})_{II}.
   \label{cc:R-definition}
\end{align}
Here $P_{\rm off}$ has the same off-diagonal entries as $P$ and
zero diagonal. Equation~\eqref{cc:constraint-cycle} follows from
\eqref{cc:surface-excess}; the negative cross term is the actual
intersection $F_iF_j=\sum_pQ_{ij,p}$ with multiplicity one.

\subsection{Ampleness and the positive constraint matrix}

\begin{lemma}\label{cc:exceptional-ampleness}
The classes $T_i,Z_i$ are nef, $Z_i^2>0$, and
\begin{align}
 Z_i^2&\ge k_i+\eta_i,\label{cc:Z-bound}\\
 |\Delta_i|/4&\le .01d^2D_i,\qquad T_i^2\ge .94d^2D_i,
                                      \label{cc:T-bound}\\
 B_i^2&\ge T_i^2+Z_i^2+2\sqrt{T_i^2Z_i^2}.
                                      \label{cc:B-bound}
\end{align}
\end{lemma}
\begin{proof}
On $S_i^\sharp$ write
$Z_i'=\rho_i^*Z_i-\sum_{j,p}(t_j/t_i)e_{ij,p}$ and set
$u_i'=h|_{F_i}/t_i$. With $p:F_i\to S_i^\sharp$, the
projective-bundle formulas give
\begin{equation}\label{cc:exceptional-volume}
 p_*(u_i')^2=2Z_i',\qquad
 \deg_{F_i}(u_i')^3=3(Z_i')^2-\Delta_i/4.
\end{equation}
The discriminant $4c_2-c_1^2$ is unchanged by a line-bundle twist,
so the formula follows from the tautological relation for
$\rho_i^*N_i(-dH)$ in the lines convention.

For an ample divisor $A$ downstairs, $u_i'-\varepsilon p^*A$
remains ample for sufficiently small $\varepsilon>0$. Pushing its
square down shows that $Z_i'-\varepsilon A$ is nef. Thus $Z_i'$
is ample. Testing strict transforms of curves with their
nonnegative exceptional corrections shows that $Z_i$ is nef.
Positivity of the cube in \eqref{cc:exceptional-volume} gives
$(Z_i')^2>\Delta_i/12$. The mixed divisor inequality gives
\begin{equation}\label{cc:negative-discriminant}
 4\bigl((Z_i')^2\bigr)^2\ge
 \bigl(3(Z_i')^2-\Delta_i/4\bigr)(Z_i')^2.
\end{equation}
Since $(Z_i')^2>0$, this implies $(Z_i')^2\ge-\Delta_i/4$.
Now $(Z_i')^2=Z_i^2-k_i$, proving \eqref{cc:Z-bound}.

The bundle $N_i^\vee(dH)$ is generated away from finitely many
pair-intersection points. Its determinant has a section nonzero
at the generic point of every curve, hence is nef. Its half-class
is $T_i$. Condition~\eqref{cc:discriminant-condition} gives
$|\Delta_i|/4\le.01d^2D_i$ using
$\eta_i=|\Delta_i|/4$ for negative discriminant; positive
discriminant gives a stronger bound because $\eta_i=\Delta_i/12$.
The assertion is immediate for auxiliaries. The identity
\begin{equation}\label{cc:T-square}
 T_i^2=\delta_i+n_{ii}-\Delta_i/4
\end{equation}
now yields \eqref{cc:T-bound}, using
$\delta_i\ge.95d^2D_i$ and $n_{ii}\ge.95D_i^2/v$.
The surface index theorem for the nef classes $T_i,Z_i$ proves
\eqref{cc:B-bound}.
\end{proof}

\begin{lemma}\label{cc:matrix-positive}
Put
\begin{equation}\label{cc:K-Sigma}
 K=\diag(\delta_i)+DD^{\mathsf t}/v,\qquad
 \Sigma=\diag_{i\in I}(s_i),\qquad
 s_i=\tfrac12d\sqrt{D_iZ_i^2}.
\end{equation}
Then $K>0$, every $s_i>0$, and
\begin{equation}\label{cc:matrix-domination}
 R\ge G_IK^{-1}G_I^{\mathsf t}+\Sigma>0.
\end{equation}
\end{lemma}
\begin{proof}
Positivity of $K$ follows from $\delta_i\ge.95d^2D_i$.
As $G=K+J$, multiplication gives
\begin{equation}\label{cc:matrix-identity}
 R-G_IK^{-1}G_I^{\mathsf t}
 =\diag_I(B_i^2-k_i-G_{ii})
  -2(P_{\rm off})_{II}-(J+JK^{-1}J)_{II}.
\end{equation}
Use Cauchy--Schwarz in the $K^{-1}$ pairing, followed by
$K^{-1}\le\diag(\delta_i^{-1})$ on its two squared terms.
Equations~\eqref{cc:small-gram} and
\eqref{cc:second-capacity-formula} give
\begin{equation}\label{cc:J-matrix-bound}
 |(J+JK^{-1}J)_{ij}|
 \le\left(.05+\frac{.05^2}{.95\cdot2.95}\right)
       \frac{D_iD_j}{v}
 \le .06\frac{D_iD_j}{v}.
\end{equation}
This is a quadratic-form comparison, not an entrywise bound on
$K^{-1}$. Auxiliary rows vanish identically.

For nonauxiliary $i$, the diagonal term of
\eqref{cc:matrix-identity}, after the diagonal loss in
\eqref{cc:J-matrix-bound}, is at least
$(2\sqrt{.94}-.1)d\sqrt{D_iZ_i^2}$. To see this, substitute
\eqref{cc:T-square} into \eqref{cc:B-bound}, use
$Z_i^2-k_i\ge\eta_i$, and bound
$|\Delta_i|/4+.06D_i^2/v$ by
$.1d\sqrt{D_i\eta_i}\le.1d\sqrt{D_iZ_i^2}$.
For auxiliaries, both discriminant and $J$ losses vanish, so the
same bound holds.

For a real vector $w$, use
$2|w_iw_j|\le(t_j/t_i)w_i^2+(t_i/t_j)w_j^2$.
Since $.95D_iD_j/v\le n_{ij}\le1.05D_iD_j/v$ for $i\ne j$,
the off-diagonal loss assigned to row $i$ is at most
\begin{equation}\label{cc:row-loss}
 (2+.06/.95)\sum_{j\ne i}n_{ij}t_j/t_i
 \le(2+.06/.95)\sqrt{k_i(1.05/2.95)d^2D_i}.
\end{equation}
The last step is Cauchy and the capacity bound. Finally
$k_i\le Z_i^2$ and
\begin{equation}\label{cc:constant-margin}
 2\sqrt{.94}-.1-(2+.06/.95)\sqrt{1.05/2.95}>.5
\end{equation}
leave a diagonal remainder at least $s_i$, proving
\eqref{cc:matrix-domination}.
\end{proof}

\begin{proposition}[The exact supported minimum]\label{cc:exact-minimum}
For fixed $c,h$, the exceptional constraints have actual supported
solutions, with minimum square
\begin{equation}\label{cc:exact-minimum-value}
 \min\alpha^2=c^{\mathsf t}
       (G-G_I^{\mathsf t}R^{-1}G_I)c.
\end{equation}
Rational data have an actual rational minimizing cycle.
For $I=\varnothing$, the formula reads $c^{\mathsf t}Gc$.
\end{proposition}
\begin{proof}
Set $b=G_Ic$ and $\Lambda=\diag_I(B_i^2)$. At fixed $r$, the
surface index theorem and \eqref{cc:constraint-linear} reduce
the variable part of the square to
\begin{equation}\label{cc:quadratic-minimization}
 r^{\mathsf t}r-(b-Cr)^{\mathsf t}\Lambda^{-1}(b-Cr).
\end{equation}
Since $R=\Lambda-CC^{\mathsf t}>0$, the Schur complement makes
this a strictly convex expression. Its minimum is
$-b^{\mathsf t}R^{-1}b$, realized by
\begin{equation}\label{cc:optimizers}
 r_*=-C^{\mathsf t}R^{-1}b,\qquad
 U_i=(R^{-1}b)_iB_i.
\end{equation}
Indeed $b-Cr_*=\Lambda R^{-1}b$. These choices meet every
constraint and attain equality in the surface index theorem.
They have actual real divisor and cycle representatives in
\eqref{cc:support-decomposition}, and rational ones for rational
data. No global $h$-primitivity of the minimizers is asserted.
\end{proof}

\subsection{The uniform estimate}

\begin{proof}[Proof of Theorem~\ref{cc:second-cost}]
Assume first $I\ne\varnothing$. The exact minimum, matrix
domination, and Woodbury identity give
\begin{equation}\label{cc:Woodbury}
 \alpha^2-c^{\mathsf t}Jc\ge c^{\mathsf t}A^{-1}c,\qquad
 A=K^{-1}+K^{-1}G_I^{\mathsf t}\Sigma^{-1}G_IK^{-1}.
\end{equation}
Let $w_i=\operatorname{sgn}(c_i)D_i$ on nonauxiliary indices
and $w_i=0$ on auxiliaries. We shall use
\begin{equation}\label{cc:dual-bounds}
 w^{\mathsf t}K^{-1}w\le\frac{v}{.95\cdot2.95},\qquad
 |(GK^{-1}w)_i|\le1.02D_i,
\end{equation}
with zero entries in the second expression on auxiliary rows.

The first inequality follows from the diagonal upper bound for
$K^{-1}$ and capacity. For the second, put
$r_i=D_i^2/\delta_i$, $a=\sum_i r_i$, $u_i=w_i/D_i$, and
$b=(\sum_i r_iu_i)/(v+a)$. Sherman--Morrison gives
\begin{equation}\label{cc:cube-estimate}
 D_i(K^{-1}w)_i=r_i(u_i-b),\qquad
 \sum_i r_i|u_i-b|\le a\le\frac{v}{.95\cdot2.95}.
\end{equation}
The middle expression is convex on $|u_i|\le1$, and at a cube
vertex equals $a-(\sum_i r_iu_i)^2/(v+a)\le a$.
Thus $|(JK^{-1}w)_i|<.02D_i$. The identity
$GK^{-1}w=w+JK^{-1}w$ proves \eqref{cc:dual-bounds}, including
the zero auxiliary rows.

Set $U=\sum_{j\in I}D_jt_j^2$. Except for at most one index,
$D_it_i^2\le U/2$. For all these indices,
\begin{equation}\label{cc:nondominant-index}
 k_i\ge\frac{.95D_iU}{2vt_i^2}.
\end{equation}
Using $Z_i^2\ge k_i$, Cauchy, and capacity, we obtain
\begin{equation}\label{cc:nondominant-sum}
 \sum_{\text{these }i}\frac{D_i^2}{s_i}
 \le 2v\sqrt{2/(.95\cdot2.95)}.
\end{equation}
If the one possible remaining index is nonauxiliary,
\eqref{cc:discriminant-condition} gives
$D_i^2/s_i\le(.2/.06)v$. If it is auxiliary, it contributes
zero by \eqref{cc:dual-bounds}. Therefore
\begin{equation}\label{cc:total-dual-square}
 \sum_{\substack{i\in I\\\Delta_i\ne0}}D_i^2/s_i<5.04v,\qquad
 w^{\mathsf t}Aw\le
 \left(\frac1{.95\cdot2.95}+1.02^2\cdot5.04\right)v<6v.
\end{equation}
Cauchy in the $A$ pairing gives
$c^{\mathsf t}A^{-1}c\ge(c^{\mathsf t}w)^2/(6v)$.
Together with \eqref{cc:Woodbury}, this proves the bound.
If $w=0$, it follows directly from $A^{-1}>0$.

For $I=\varnothing$,
$\alpha^2-c^{\mathsf t}Jc=c^{\mathsf t}Kc$.
The first-level proof with $\epsilon=.95$ and the stronger
capacity gives an even stronger estimate.

Finally, by \eqref{cc:surface-proportionality}, the class
$\sum_i c_iS_i-(\sum_i c_iD_i/v)H^2$ is fully primitive.
Its square is $c^{\mathsf t}Jc$, proving the stated interpretation.
\end{proof}

\begin{corollary}[A fixed primitive target]\label{cc:second-fixed-target}
For nonzero primitive $x\in\N^2(X)$ choose primitive $T_0$ with
$xT_0\ne0$. Every configuration of the theorem with primitive
pushdown $x$ satisfies
\begin{equation}\label{cc:second-target-gap}
 \alpha^2-x^2\ge\frac{|xT_0|^2}{6vC_{T_0}^2}>0.
\end{equation}
Additional multiples of $H^2$ in the pushdown are allowed.
\end{corollary}
\begin{proof}
Auxiliary surfaces pair to zero with $T_0$. By
Lemma~\ref{cc:bounded-test},
$|xT_0|\le C_{T_0}\sum_{\Delta_i\ne0}|c_i|D_i$.
Apply \eqref{cc:uniform-second-bound}.
\end{proof}

The exact minimum \eqref{cc:exact-minimum-value} is distinct from
the uniform estimate \eqref{cc:uniform-second-bound}. Optimality
of $1/6$ is not asserted. The result controls the specified curve
blowup and one subsequent round of any subset of its designated
surface blowups, including all their actual point-supported
corrections. It does not control arbitrary further centres,
unrelated models, or correspondences passing through
non-point-supported pieces. Proposition~\ref{cc:quadric-example}
shows why unrestricted persistence of the first cost would fail.

\section{Actual representatives satisfying the contraction hypotheses}
\label{sec:contraction-realization}

The quantitative hypotheses of Theorem~\ref{cc:second-cost} have
actual coverage for every fixed finite packet of primitive numerical
classes. We construct vector bundles and smooth determinantal
surfaces on the original fourfold. The class equalities are integral
Chow equalities after clearing the original denominators.

\begin{theorem}[Coverage of finite primitive packets]\label{re:coverage}
Let $X$ be a smooth projective integral fourfold over an
algebraically closed field of characteristic $p>0$, let $H$ be
very ample, and let $z_0=0,z_1,\ldots,z_m\in\CH^2(X)_{\Q}$
have fully primitive numerical images. There are an integer $a>0$,
integral lifts $w_i\in\CH^2(X)$ of $az_i$, with $w_0=0$, and
actual bundles $V_i$ of common rank $r\ge3$ such that, for
every sufficiently large $t$, one can find smooth integral surfaces
$S_i\subset X$, pairwise transverse without triple intersections,
with
\begin{equation}\label{re:bundle-and-surface}
 c_1(V_i)=0,\qquad c_2(V_i)=w_i,\qquad
 [S_i]=w_i+\binom r2t^2H^2\quad\text{in }\CH^2(X).
\end{equation}
In the notation of \eqref{cc:initial-data} and
\eqref{cc:second-data},
\begin{equation}\label{re:Gram-and-degrees}
 D_i=\binom r2t^2v,\qquad
 H[S_i]\equiv\binom r2t^2H^3,\qquad
 J_{ij}=a^2\deg_X(z_iz_j).
\end{equation}
For sufficiently large $t$, every $\Delta_i$ is positive. After
fixing such a $t$, a sufficiently large $d$ satisfies all the
hypotheses of Theorem~\ref{cc:second-cost}, including generation
of $I_{\cup S_i}((d-1)H)$.
\end{theorem}

The integer $a$ clears denominators and is unrelated to the normal
degrees $a_i$ in
\eqref{cc:initial-data}. We compute the normal discriminant in
full in order to justify the order of choices.

\subsection{Integral Chern classes and actual bundles}

\begin{lemma}\label{re:leading-Chern}
For an integral surface $Z\subset X$,
\begin{equation}\label{re:structure-sheaf-Chern}
 \rk[\cO_Z]=0,\qquad c_1([\cO_Z])=0,\qquad
 c_2([\cO_Z])=-[Z]
\end{equation}
in integral Chow groups.
\end{lemma}
\begin{proof}
Use a finite locally free resolution to regard $[\cO_Z]$ as a
class in $K_0(X)$. It restricts to zero on $X\setminus Z$.
Thus its rank and first Chern class vanish, and Chow localization
gives $c_2([\cO_Z])=b[Z]$ for an integer $b$.
Its degree-two Chern character is $-b[Z]$. The leading coefficient
of $\chi(\cO_Z(nH))$ is $\deg(H^2Z)/2$; Riemann--Roch applied
to the resolution gives the same coefficient as
$-b\deg(H^2Z)/2$. As $\deg(H^2Z)>0$, $b=-1$.
This determines an integral coefficient separately for every
integral $Z$ and does not divide an equality in a Chow group with
possible torsion. We use the usual localization and Chern-class
formulas as in \cite{Fulton}.
\end{proof}

\begin{lemma}\label{re:normalized-bundles}
For a fixed finite list $w_i\in\CH^2(X)$ there are actual bundles
$V_i$ of a common rank $r\ge3$ satisfying
$c_1(V_i)=0$ and $c_2(V_i)=w_i$ in integral Chow groups.
\end{lemma}
\begin{proof}
Choose integral representatives $w_i=\sum_Zm_{iZ}[Z]$ and put
\begin{equation}\label{re:virtual-class}
 A_i=-\sum_Zm_{iZ}[\cO_Z]\in K_0(X).
\end{equation}
Lemma~\ref{re:leading-Chern} gives rank zero, first Chern class
zero, and second Chern class $w_i$. Write
$A_i=[F_i]-[G_i]$ with $F_i,G_i$ bundles of equal rank.
For a common $b>0$, choose surjections
$\cO_X^r\to G_i^\vee(bH)$, padding the finite generating lists
to the same $r\ge3$. Dualization and twisting give a subbundle
$G_i\hookrightarrow\cO_X(bH)^r$ with locally free quotient.
Hence the actual bundle
\begin{equation}\label{re:actual-bundle}
 E_i=F_i\oplus\bigl(\cO_X(bH)^r/G_i\bigr)
\end{equation}
has class $A_i+r[\cO_X(bH)]$ in $K_0(X)$, and
\begin{equation}\label{re:unnormalized-Chern}
 c_1(E_i)=rbH,\qquad c_2(E_i)=w_i+\binom r2b^2H^2.
\end{equation}
The twist formula therefore gives the required classes for
$V_i=E_i(-bH)$.

The rank is fixed before normalization. Alternatively it can be
increased by adding trivial summands to the normalized $V_i$.
Adding trivial summands to $E_i$ without the corresponding change
would not preserve \eqref{re:unnormalized-Chern}, and is not
the construction used here.
\end{proof}

This auxiliary construction prescribes a second Chern class at a
common unrestricted rank. It does not assert rank four or a
symplectic structure.

\subsection{Simultaneous smooth determinantal surfaces}

\begin{lemma}\label{re:determinantal-surfaces}
For fixed bundles as in Lemma~\ref{re:normalized-bundles} and
every sufficiently large $t$, independent general maps
$\cO_X^{r-1}\to V_i(tH)$ have smooth integral first rank-drop
loci $S_i$, pairwise transverse and with no triple intersections.
Their integral classes are
\begin{equation}\label{re:surface-class}
 [S_i]=c_2(V_i(tH))=w_i+\binom r2t^2H^2.
\end{equation}
\end{lemma}
\begin{proof}
For large $t$, global sections of each $V_i(tH)$ surject onto
first jets at every point. For an $r$ by $r-1$ value matrix, the
first rank-drop stratum has codimension two and the next has
codimension six. At a first drop, failure of the two normal
differentials to be independent in a four-dimensional cotangent
space imposes three more conditions. Thus a singular first drop
has total bad codimension at least five. Two first drops impose
four value conditions; failure of their combined normal differential
imposes one further condition. Three drops impose six conditions.
Since $\dim X=4$, a general tuple avoids all these bad incidences.
The argument uses ordinary first jets and works in characteristic
two as well.

On $X\times\PP^{r-2}$ the incidence of kernel lines is the zero
scheme of the corresponding section of
$V_i(tH)\boxtimes\cO(1)$. No deeper drop occurs. The kernel
is therefore a unique line, and solving the pivot equations gives
a scheme isomorphism between this incidence and $S_i$. Its class
pushes forward to $c_2(V_i(tH))$, whose degree against $H^2$
is positive for large $t$. Thus the incidence is nonempty and
has the expected codimension $r$.

For connectedness use its Koszul resolution. In exterior degree
$j\ge1$ the term is
\begin{equation}\label{re:Koszul-term}
 \bigwedge^jV_i^\vee(-jtH)\boxtimes\cO_{\PP^{r-2}}(-j).
\end{equation}
For sufficiently large $t$, Serre duality and Serre vanishing
allow cohomology of the first factor only in degree four.
The negative line bundle on the projective space can have
cohomology only in degree $r-2$. Including the Koszul shift,
every nonconstant term has total degree at least
$4+(r-2)-r=2$. The degree-zero cohomology of the incidence is
therefore exactly the ground field. The smooth proper surface
is connected and hence integral. The joint differential conditions
give transversality of pairs and exclude triples. Finally the
twist formula proves \eqref{re:surface-class}.
\end{proof}

The proof uses a single nonempty open subset of a finite-dimensional
parameter space over the algebraically closed field. It involves
neither an infinite intersection of open conditions nor a lift of
$X$.

\subsection{The normal discriminant}

Assume the $w_i$ are numerically primitive. Put $b_j=\binom rj$,
with $b_j=0$ for $j>r$, and fix
\begin{equation}\label{re:fixed-Chern-numbers}
 \gamma_i=\deg_X(Hc_3(V_i)),\qquad
 \beta_i=\deg_Xc_4(V_i).
\end{equation}
The surface classes give
\begin{equation}\label{re:exact-Gram}
 D_i=b_2t^2v,\quad H[S_i]\equiv b_2t^2H^3,\quad
 n_{ij}=b_2^2t^4v+\deg_X(w_iw_j),\quad
 J_{ij}=\deg_X(w_iw_j).
\end{equation}

\begin{proposition}[Normal-bundle calculation]\label{re:normal-calculation}
On $S_i$ let $K_i$ be the kernel line, $Q_i$ the rank-two
cokernel, and $\xi_i=c_1(K_i^\vee)$. Then
\begin{equation}\label{re:normal-sequence}
 \begin{gathered}
 0\longrightarrow K_i\longrightarrow\cO_{S_i}^{r-1}
 \longrightarrow V_i(tH)|_{S_i}\longrightarrow Q_i
 \longrightarrow0,\\
 N_i=K_i^\vee\otimes Q_i,\qquad c_1(N_i)=rtH+\xi_i.
 \end{gathered}
\end{equation}
The intersection numbers are
\begin{align}
 \deg_{S_i}(H\xi_i)&=b_3t^3v+\gamma_i,
                           \label{re:H-xi}\\
 \deg_{S_i}\xi_i^2&=b_4t^4v+(r-3)t\gamma_i+\beta_i,
                           \label{re:xi-square}\\
 a_i&=(rb_2+b_3)t^3v+\gamma_i,
                           \label{re:normal-degree}\\
 \deg_{S_i}c_1(N_i)^2
 &=(r^2b_2+2rb_3+b_4)t^4v+3(r-1)t\gamma_i+\beta_i,
                           \label{re:normal-square}\\
 \Delta_i&=\frac{r(r-1)(r-2)(r+1)}8t^4v
       -3(r-1)t\gamma_i+4\deg_X(w_i^2)-\beta_i.
                           \label{re:discriminant}
\end{align}
\end{proposition}
\begin{proof}
The normal space to the first rank-drop stratum is
$\operatorname{Hom}(K_i,Q_i)$. Transversality identifies it with
$N_i$. The exact sequence then gives its first Chern class in
\eqref{re:normal-sequence}.

In the incidence scheme, $K_i$ is the tautological line from
$\PP^{r-2}$. Expanding the top Chern class of
$V_i(tH)\boxtimes\cO(1)$ and pushing down yields
\begin{equation}\label{re:incidence-pushforward}
 (\operatorname{pr}_X)_*(\xi_i^j[S_i])
 =c_{2+j}(V_i(tH))\qquad(j=0,1,2).
\end{equation}
The twist formula, $c_1(V_i)=0$, and numerical $H^2w_i=0$
give \eqref{re:H-xi} and \eqref{re:xi-square}. Expanding
$(rtH+\xi_i)^2$ gives \eqref{re:normal-degree} and
\eqref{re:normal-square}. Finally \eqref{re:exact-Gram} gives
\eqref{re:discriminant}, using
\begin{equation}\label{re:leading-discriminant}
 4b_2^2-r^2b_2-2rb_3-b_4
 =\frac{r(r-1)(r-2)(r+1)}8.
\end{equation}
These are integral intersection numbers, not coefficients reduced
modulo the characteristic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{re:coverage}]
Choose $a>0$ clearing the denominators and integral lifts $w_i$
whose rational images are $az_i$, with $w_0=0$.
Apply Lemmas~\ref{re:normalized-bundles} and
\ref{re:determinantal-surfaces}. Equations
\eqref{re:surface-class} and \eqref{re:exact-Gram} give
\eqref{re:bundle-and-surface} and \eqref{re:Gram-and-degrees}.
For $r\ge3$ the leading coefficient in
\eqref{re:discriminant} is positive, so every $\Delta_i>0$ for
large $t$. The matrix $J$ is fixed, while $D_iD_j$ grows as
$t^4$. First choose $t$ large enough for positive discriminants
and the Gram bound in \eqref{cc:small-gram}. The surfaces and
their normal bundles are now fixed. Then take $d$ large enough
for the remaining normal-degree bound, all inequalities
\eqref{cc:discriminant-condition}, and ideal generation.
There is no upper restriction on this last choice. A general
$T\in|dH|$ supplies the required disjoint smooth centre curves.
\end{proof}

In particular $[S_i]-[S_0]=w_i$ in integral Chow, with rational
image $az_i$. A fixed real primitive
subspace is treated by choosing a finite rational basis of the
numerical primitive space and then taking real combinations of
these actual representatives. The real combinations themselves
are not called integral Chow classes.

The theorem constructs representatives satisfying all the
quantitative conditions; arbitrary representatives and low-degree
choices need not satisfy them. Its consequence concerns the
specified curve blowup and one round of designated surface
blowups in Theorem~\ref{cc:second-cost}, with no assertion about
arbitrary further modifications.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}